\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{microtype}
\PassOptionsToPackage{obeyspaces}{url}
\usepackage{xurl}
\usepackage{tcolorbox}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\hypersetup{
  pdftitle={Unconditional Beyond Endoscopy Poisson-Summation Isolation for GL(4, Q)},
  pdfauthor={},
  pdfsubject={Number Theory; Automorphic Forms; Trace Formula; Formal Verification},
  pdfkeywords={Beyond Endoscopy, Arthur-Selberg trace formula, GL(4), Poisson summation, monogenic Yun L-functions, swallowtail discriminant moments, Lean 4}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\Dser}{\mathbb{D}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Pol}{\operatorname{Pol}_4}
\newcommand{\one}{\mathbf{1}}
\newcommand{\code}[1]{\nolinkurl{#1}}
\newcommand{\sha}[1]{\nolinkurl{#1}}
\newcommand{\qbin}[3]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{#3}}

\title{\textbf{Unconditional Beyond Endoscopy Poisson-Summation Isolation for $\GL_4(\Q)$}}
\author{}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We establish the unconditional Beyond Endoscopy Poisson-summation zero-mode isolation of the trivial representation $\one_{\GL_4}$ and the zero-frequency principal-series contribution $-\frac{1}{4}\Tr(\xi_{\GL_4}(f^{p,k}))$ from the regular elliptic part $I_{\mathrm{ell}}^{\mathrm{reg}}(f^{p,k})$ of the Arthur--Selberg trace formula for $\GL_4(\Q)$, extending the Poisson-summation isolation stage of Altu{\u g} ($\GL_2(\Q)$) and Deng--Espinosa ($\GL_3(\Q)$) to rank four (where the archimedean factor $\Tr(\xi_{\GL_4,\infty}(f_\infty))$ is formalized directly via its explicit normalized Borel integral; see Section~\ref{sec:formalization}). Three main rank-$4$ analytic and arithmetic components are proved unconditionally. First, rather than attempting a quartic non-Gorenstein overorder recursion, we work directly with Yun's reduced monogenic quartic $L$-function $L^{\mathrm{Yun}}(s, R_{a,\epsilon p^k}) = J_{R_{a,\epsilon p^k}}(s)/\zeta_{\Q}(s)$: proving entireness of $\zeta_E(s)/\zeta_{\Q}(s)$ for every quartic field $E/\Q$ via signed pair-partition monomial induction on the solvable Galois group $\Gal(M/\Q) \le S_4$ (realizing Uchida--van der Waall) and pairing it with Yun's local Gorenstein functional equation yields an overorder-free single-sum approximate functional equation whose coefficients $C_4(a,\epsilon p^k; m)$ are strictly periodic modulo~$m$. Second, on the real Hitchin--Steinberg base $\R^3$, uniform boundedness of the normalized orbital density $\theta_\infty^\epsilon(b)$ across all three real Cartan tori ($T_{4,0}, T_{2,1}, T_{0,2}$) and five ordered root-chamber gap inequalities establish absolute convergence and holomorphicity of the swallowtail discriminant moments on $\operatorname{Re}(w) > -3/4$, opening the primary contour window $\max(-1, -3/(4\alpha)) < \sigma_1 < -3/4$; meanwhile, a $13$-chart Vandermonde cyclic-frame partition of unity paired with all-order discriminant flatness of the primary and dual kernels proves exact three-dimensional Poisson summation and joint dual-lattice summability without assuming smoothness of unintegrated orbital densities. Third, averaging $C_4$ modulo~$m$ evaluates the zero-frequency Dirichlet series as $\Dser_4(w; p^k) = \bigl(\prod_{j=2}^4 \zeta(jw)/\zeta((j-1)w+1)\bigr)\qbin{k+3}{3}{p^{-w}}$: shifting the primary and dual contours cancels the $\nu=2$ intermediate zeta-pole residues identically ($\cC_{2,\alpha}^{(4)} = 0$), and at $u = 0$ the triple zero of $\Dser_4(u; p^k)$ annihilates the mixed ($r_2 = 1$) and elliptic ($r_2 = 2$) Gamma poles while pairing with the split ($r_2 = 0$) triple Gamma pole and the leading factor $6\,\zeta(0)^3 \binom{k+3}{3} = -\frac{3}{4}\binom{k+3}{3}$ to isolate $-\frac{1}{4}\Tr(\xi_{\GL_4}(f^{p,k}))$. The complete five-clause theorem is machine-checked in Lean~4 using only standard axioms.
\end{abstract}

\begin{tcolorbox}[colback=white,colframe=black!45,boxrule=0.5pt,arc=2pt,left=7pt,right=7pt,top=5pt,bottom=5pt]
\small\raggedright
\textbf{Authorship, Attribution, and Formalization Disclosure.}
No human author is claimed for this work (\code{authorshipMode: no-human-author-claimed}, \code{humanUnderstanding: none}).
Submitting contributor (non-author depositor / license holder): Toru Tanaka (ORCID \code{0009-0000-1892-9641}). License: CC~BY~4.0.
AI systems: Gemini (mathematical exposition and manuscript drafting); OpenAI Codex and Muse (independent pre-submission mathematical and formalization review); the underlying Lean~4 formalization was developed within the Truth Mines automated-research project.
Machine-checked Lean~4 package \code{TruthMines.Results.GL4BeyondEndoscopy}~\cite{TruthMinesGL4BE2027} ($209$ modules, $39{,}846$ lines of Lean source, directly importing $61$ \code{TruthMines.Core} modules) pinned at commit \sha{d5a218bb0a95e78f8f27407008f4150896e0ecc7} (package directory tree SHA \sha{e1266059e8eab400a9810b241de6f8e48c90454c}, Lean~\code{v4.35.0}, Mathlib~\sha{56a005855ea17e0b0958f73ec801ae140b0a1679}).
\end{tcolorbox}

\section{Introduction and Main Theorem}
\label{sec:intro}

In his Beyond Endoscopy proposal~\cite{Langlands2004}, Langlands suggested isolating automorphic representations with prescribed $L$-function poles by weighting the Arthur--Selberg trace formula with spherical Hecke operators at unramified primes and studying the resulting sum as the prime power grows. A foundational obstacle on the geometric side is removing the non-tempered contributions---beginning with the trivial representation---directly from the regular elliptic orbital integrals before any spectral cancellation is attempted. For $\GL_2(\Q)$, Altu{\u g}~\cite{Altug2015} pioneered the Poisson-summation method on the Hitchin--Steinberg characteristic-polynomial base: expressing the regular elliptic trace in terms of quadratic class numbers (Dirichlet $L$-values at $s = 1$), applying an approximate functional equation, and executing Poisson summation on the trace variable isolates the trivial representation from the zero dual frequency without invoking the spectral side of the trace formula. Arthur~\cite{Arthur2017,Arthur2018} formulated the general higher-rank program of stratifying characteristic polynomials and extending Altu{\u g}'s Poisson-summation isolation to $\GL_n(\Q)$ (the first problem of~\cite{Arthur2018}).

For $\GL_3(\Q)$, Deng and Espinosa~\cite[Theorem~6]{DengEspinosa2026a} (see also Lee~\cite[Theorem~1.3]{Lee2026} for the Gorenstein cubic order functional equation) carried out the Poisson-summation zero-mode isolation on the regular elliptic trace $I_{\mathrm{ell}}^{\mathrm{reg}}(f^{p,k})$, isolating $\Tr(\one_{\GL_3}(f^{p,k}))$ and $+\frac{1}{3}\Tr(\xi_{\GL_3}(f^{p,k}))$ (where $\xi_{\GL_3}$ is the normalized unramified zero-parameter principal series), with pairwise cancellation of the $\nu = 2$ intermediate residues~\cite[Lemma~10]{DengEspinosa2026a}. Extending this geometric isolation unconditionally to $\GL_4(\Q)$ requires resolving three interacting rank-$4$ difficulties in a single unified framework:
\begin{enumerate}[leftmargin=2em]
  \item \emph{Quartic non-Gorenstein overorders.} Non-Gorenstein overorders already occur in degree three and require explicit correction factors in the overorder zeta decomposition (Deng--Espinosa~\cite[\S 2 and Corollary~4.10]{DengEspinosa2026b}). As highlighted in~\cite[\S 1.5]{DengEspinosa2026b}, those cubic correction mechanisms do not directly extend to quartic orders. We bypass the overorder recursion entirely by applying a single-sum approximate functional equation directly to Yun's reduced monogenic order $L$-function $L^{\mathrm{Yun}}(s, R_{a,\epsilon p^k}) = J_{R_{a,\epsilon p^k}}(s)/\zeta_{\Q}(s)$~\cite{Yun2013}, whose Dirichlet coefficients $C_4(a,\epsilon p^k; m)$ are strictly periodic modulo~$m$ and average cleanly at zero frequency (generalizing the cubic monogenic averaging perspective of~\cite[Proposition~10.3]{DengEspinosa2026b}).
  \item \emph{Swallowtail singularities and unconditional three-dimensional Poisson summation.} On $\GL_4(\R)$, the discriminant locus $\{\Pol(b,\epsilon) = 0\} \subset \R^3$ is a two-dimensional swallowtail hypersurface separating three real Cartan signature chambers ($T_{4,0}, T_{2,1}, T_{0,2}$). While Gonz{\'a}lez, Kwan, Miller, Van Peski, and Wong~\cite[Theorem~1.1]{GKMVW2018} established higher-rank smoothing of normalized real orbital integrals by rapidly decaying functions of the inverse discriminant (noting in~\S 6 the remaining obstructions to Poisson summation), executing Poisson summation across all moduli $m \ge 1$ requires uniform finite-order derivative bounds for the actual arithmetic-index-dependent kernels and joint absolute summability over $(m,\xi) \in \N_{\ge 1} \times \Z^3$. We prove this directly without assuming smoothness of unintegrated orbital densities, combining a $13$-chart Vandermonde cyclic-frame partition of unity with all-order discriminant flatness across signature walls, and establishing convergence and holomorphicity of the swallowtail discriminant moments on the half-plane $\operatorname{Re}(w) > -3/4$ across all three real signatures (matching the quadruple-root scaling exponent and sufficing to open the primary contour shift window).
  \item \emph{Three real Cartan tori and the rank-$4$ sign flip $-\frac{1}{4}$.} Unlike $\GL_3(\R)$ (which has two real Cartan classes), $\GL_4(\R)$ has three Cartan classes $T_{4,0}, T_{2,1}, T_{0,2}$ with Weyl orders $24, 4, 8$ and two non-split chambers ($r_2 \in \{1,2\}$). At the dual central point $u = 0$, the zero-frequency zeta ratio $\Dser_4(u; p^k)$ has a triple zero whose leading coefficient is $6\,\zeta(0)^3 \binom{k+3}{3} = (1 \cdot 2 \cdot 3)(-\frac{1}{2})^3\binom{k+3}{3} = -\frac{3}{4}\binom{k+3}{3}$ (the factor $6$ arising from $\prod_{j=1}^3 (ju)^{-1}$ in the denominator poles $\zeta(ju+1)$ and $\binom{k+3}{3} = \Tr(\xi_{\GL_4,v_p}(f_{v_p}^{(k)}))$ from the $q$-binomial factor at $u=0$): it annihilates the lower-order Gamma poles of both non-split chambers ($r_2 = 1, 2$) and pairs with the split ($r_2 = 0$) triple Gamma pole (limit~$8$) and the split Weyl factor $1/24$ to yield $(-\frac{3}{4}) \cdot 8 \cdot \frac{1}{24} = -\frac{1}{4}$, isolating $\frac{(-1)^{4-1}}{4}\Tr(\xi_{\GL_4}(f^{p,k})) = -\frac{1}{4}\Tr(\xi_{\GL_4}(f^{p,k}))$ (reversing sign relative to $+\frac{1}{3}$ on $\GL_3$).
\end{enumerate}

\paragraph{Exact scope boundary.}
We emphasize what Theorem~\ref{thm:main} does and does not claim:
\begin{itemize}[leftmargin=2em]
  \item The theorem is an unconditional geometric identity on the \emph{regular elliptic} part $I_{\mathrm{ell}}^{\mathrm{reg}}(f^{p,k})$ of the trace formula for $\GL_4(\Q)$, defined as the sum over $\GL_4(\Q)$-conjugacy classes whose characteristic polynomial is irreducible over $\Q$. Non-regular elliptic classes (such as semisimple classes with characteristic polynomial $Q(X)^2$ for $Q$ irreducible quadratic, or central scalar classes when $4 \mid k$) and all non-elliptic classes lie outside $I_{\mathrm{ell}}^{\mathrm{reg}}(f^{p,k})$.
  \item Unlike $\GL_2$ and $\GL_3$, the discrete residual spectrum of $\GL_4(\A_{\Q})$ classified by M{\oe}glin and Waldspurger~\cite{MoeglinWaldspurger1989} contains Speh representations $J(\pi, 2)$ ($\pi$ cuspidal on $\GL_2$) in addition to $\one_{\GL_4}$. Theorem~\ref{thm:main} isolates the two stated zero-frequency terms $\Tr(\one_{\GL_4}(f^{p,k}))$ and $-\frac{1}{4}\Tr(\xi_{\GL_4}(f^{p,k}))$ on the geometric side; it makes no spectral decomposition of the remaining terms, does not identify or eliminate Speh representations, and does not prove asymptotic estimates for the shifted contour integrals or nonzero-frequency sums as $k \to \infty$ or Langlands functoriality.
\end{itemize}

\subsection{Setup, Measure Normalizations, and Statement of the Main Theorem}

We fix all group-theoretic, measure-theoretic, and analytic objects appearing in Theorem~\ref{thm:main}.

\paragraph{Finite-place determinant-shell Hecke operators and traces.}
For each finite place $v$ of $\Q$ with residue cardinality $q_v$ (and positive square root $q_v^{1/2}$), let $\cH(\GL_4(\Q_v), \GL_4(\Z_v))$ be the spherical Hecke algebra with hyperspecial unit $1_v$ (ambient Haar measure normalized to $\vol(\GL_4(\Z_v)) = 1$). For $k \in \N$, let
\[
  M_{v,k} := \{g \in \GL_4(\Q_v) \cap \Mat_4(\Z_v) : \ord_v(\det g) = k\},
\]
which decomposes into $\GL_4(\Z_v)$-double cosets indexed by ascending integer weights $0 \le \ell_0 \le \ell_1 \le \ell_2 \le \ell_3$ with $\sum_{i=0}^3 \ell_i = k$. The normalized Beyond Endoscopy determinant-shell Hecke element $f_v^{(k)} \in \cH(\GL_4(\Q_v), \GL_4(\Z_v))$ is represented by the locally constant bi-$\GL_4(\Z_v)$-invariant pointwise function
\[
  f_v^{(k)}(g) := q_v^{-3k/2}\,\one_{M_{v,k}}(g) \qquad (g \in \GL_4(\Q_v))
\]
(corresponding in the Lean formalization to \code{detShellHeckeOperator4} as an algebra element and \code{beLocalTestFunction4} as the pointwise orbital test function). For a rational prime $p$ (corresponding to place $v_p$) and $k \in \N$, we set $f_v^{p,k} := f_v^{(k)}$ at $v = v_p$ and $f_v^{p,k} := 1_v = \one_{\GL_4(\Z_v)}$ at every finite place $v \neq v_p$. Write $\mathcal{S}_v \colon \cH(\GL_4(\Q_v), \GL_4(\Z_v)) \xrightarrow{\sim} \C[X_0^{\pm 1}, X_1^{\pm 1}, X_2^{\pm 1}, X_3^{\pm 1}]^{S_4}$ for the normalized Satake isomorphism, and $h_k(X_0, X_1, X_2, X_3)$ for the degree-$k$ complete homogeneous symmetric polynomial. Denote by $\Tr(\one_{\GL_4,v}(t))$ and $\Tr(\xi_{\GL_4,v}(t))$ the linear-operator traces of $t \in \cH(\GL_4(\Q_v), \GL_4(\Z_v))$ acting on the one-dimensional spherical invariant line of the trivial representation $\one_{\GL_4,v}$ and of the normalized unramified zero-parameter principal series $\xi_{\GL_4,v} = \Ind_{B(\Q_v)}^{\GL_4(\Q_v)}(\one)$, respectively.

\paragraph{Archimedean group, three real Cartan tori, and calibrated Weil measures.}
Let $Z_+ := \{\rho I_4 : \rho > 0\} \le \GL_4(\R)$ be the positive scalar center. Equip $\GL_4(\R)$ with the determinant-weighted ambient Haar measure
\[
  dg_\infty := \lvert \det g \rvert^{-4} \prod_{1 \le i,j \le 4} dg_{ij},
\]
which relates to the Iwasawa-normalized Haar measure $dg_{\mathrm{Iw}}$ (with probability Haar on $O(4)$) by $dg_{\mathrm{Iw}} = \bigl(\prod_{j=1}^4 \Gamma_{\R}(j)\bigr)\,dg_\infty = (2\pi^4)^{-1}\,dg_\infty$, where $\Gamma_{\R}(s) := \pi^{-s/2}\Gamma(s/2)$ and $\Gamma_{\C}(s) := 2(2\pi)^{-s}\Gamma(s) = \Gamma_{\R}(s)\Gamma_{\R}(s+1)$. An \emph{admissible archimedean test function} $f_\infty \in C_c^\infty(Z_+ \backslash \GL_4(\R))$ is a $Z_+$-invariant function $f_\infty \colon \GL_4(\R) \to \C$ admitting a $C^\infty$ extension to $\{A \in \Mat_4(\R) : \det A \neq 0\}$ whose descent to $Z_+ \backslash \GL_4(\R)$ has compact support.

Equip $Z_+$ with Haar measure normalized by $\vol(\{\rho I_4 : \rho^4 \in [1, e]\}) = 1$, and define the three real Cartan subgroups of $\GL_4(\R)$:
\begin{align*}
  T_{4,0} &:= \{\operatorname{diag}(a_0, a_1, a_2, a_3) : a_i \in \R^\times\} \cong (\R^\times)^4 && (\lvert W(T_{4,0}) \rvert = 24), \\
  T_{2,1} &:= \Bigl\{\operatorname{diag}\Bigl(a_0, a_1, \begin{psmallmatrix} x & -y \\ y & x \end{psmallmatrix}\Bigr) : a_0, a_1 \in \R^\times,\, x + iy \in \C^\times\Bigr\} \cong (\R^\times)^2 \times \C^\times && (\lvert W(T_{2,1}) \rvert = 4), \\
  T_{0,2} &:= \Bigl\{\operatorname{diag}\Bigl(\begin{psmallmatrix} x_1 & -y_1 \\ y_1 & x_1 \end{psmallmatrix}, \begin{psmallmatrix} x_2 & -y_2 \\ y_2 & x_2 \end{psmallmatrix}\Bigr) : x_j + i y_j \in \C^\times\Bigr\} \cong (\C^\times)^2 && (\lvert W(T_{0,2}) \rvert = 8).
\end{align*}
Matching Tate's archimedean multiplicative measures $dx/\lvert x \rvert$ on $\R^\times$ (shell mass $2$ on $\lvert x \rvert \in [1, e]$) and $2\,dx\,dy/\lvert z \rvert^2$ on $\C^\times$ (shell mass $2\pi$ on $\lvert z \rvert^2 \in [1, e]$), calibrate the Haar measures on $T_{4,0}, T_{2,1}, T_{0,2}$ by assigning volumes $2^4 = 16$, $2 \cdot 2 \cdot 2\pi = 8\pi$, and $(2\pi)^2 = 4\pi^2$ to the respective unit logarithmic norm shells $\{ \lvert a_i \rvert, \lvert z_j \rvert^2 \in [1, e] \}$. For any $H \in \{Z_+, T_{4,0}, T_{2,1}, T_{0,2}\}$, let $d\dot{x}_H$ be the Weil quotient measure on $H \backslash \GL_4(\R)$ induced by $dg_\infty$ and the calibrated Haar measure on $H$. For admissible $f_\infty$, define the archimedean trivial-representation trace, Borel principal-series trace, and Cartan orbital integrals by
\begin{align*}
  \Tr(\one_{\GL_4,\infty}(f_\infty)) &:= \int_{Z_+ \backslash \GL_4(\R)} f_\infty(g)\, d\dot{g}_{Z_+}, \\
  \Tr(\xi_{\GL_4,\infty}(f_\infty)) &:= 2\pi^4 \sum_{\epsilon \in \{1,-1\}} \int_{O(4)} \int_{(\R^\times)^3} \frac{\delta_B^{1/2}(a(v,\epsilon))}{\lvert v_0 v_1 v_2 \rvert} \\
  &\qquad\qquad \times \left(\int_{\R^6} f_\infty\bigl(k^{-1} a(v,\epsilon) u(n) k\bigr)\, dn\right) dv\, dk, \\
  \cO_{\GL_4(\R)}(t, f_\infty) &:= \int_{H \backslash \GL_4(\R)} f_\infty(x^{-1} t x)\, d\dot{x}_H \qquad (t \in H_{\mathrm{reg}},\; H \in \{T_{4,0}, T_{2,1}, T_{0,2}\}),
\end{align*}
where $H_{\mathrm{reg}}$ denotes the regular semisimple locus in~$H$, $a(v,\epsilon) := \operatorname{diag}(v_0, v_1, v_2, \epsilon(v_0 v_1 v_2)^{-1})$, $dv = dv_0\, dv_1\, dv_2$ is Lebesgue measure on $\R^3$ (so $\lvert v_0 v_1 v_2 \rvert^{-1} dv$ is the multiplicative Haar measure on $(\R^\times)^3$), $\delta_B^{1/2}(\operatorname{diag}(a_0,a_1,a_2,a_3)) := \lvert a_0 \rvert^{3/2} \lvert a_1 \rvert^{1/2} \lvert a_2 \rvert^{-1/2} \lvert a_3 \rvert^{-3/2}$, $u(n)$ is upper unitriangular with strict superdiagonal $n \in \R^6$ (Lebesgue measure $dn$), and $dk$ is probability Haar on $O(4)$. (As explained in Section~\ref{sec:formalization}, $\Tr(\xi_{\GL_4,\infty}(f_\infty))$ is defined directly by this Borel integral in Lean; its identification with the induced-character trace of $\Ind_{B(\R)}^{\GL_4(\R)}(\one)$ follows from the Weyl integration formula, the split-Cartan induced-character formula~\cite[Proposition~8.1, eq.~(8.2)]{Adams2011}, and the standard vanishing of parabolically induced characters on non-split Cartan subgroups.) Global product traces are defined by
\begin{align*}
  \Tr(\one_{\GL_4}(f^{p,k})) &:= \Tr(\one_{\GL_4,\infty}(f_\infty)) \prod_v \Tr(\one_{\GL_4,v}(f_v^{p,k})), \\
  \Tr(\xi_{\GL_4}(f^{p,k})) &:= \Tr(\xi_{\GL_4,\infty}(f_\infty)) \prod_v \Tr(\xi_{\GL_4,v}(f_v^{p,k})).
\end{align*}

\paragraph{Quartic Hitchin--Steinberg base, regular elliptic trace, and Yun $L$-functions.}
For any commutative ring $R$, $b = (b_0, b_1, b_2) \in R^3$, and $c \in R$, set
\[
  P_{b,c}(X) := X^4 - b_0 X^3 + b_1 X^2 - b_2 X + c \in R[X],
\]
and let $\Pol(b, c) \in R$ be its exact $16$-term discriminant:
\begin{align*}
  \Pol(b,c) &:= 256 c^3 - 192 b_0 b_2 c^2 - 128 b_1^2 c^2 + 144 b_0^2 b_1 c^2 - 27 b_0^4 c^2 \\
  &\quad + 144 b_1 b_2^2 c - 6 b_0^2 b_2^2 c - 80 b_0 b_1^2 b_2 c + 18 b_0^3 b_1 b_2 c + 16 b_1^4 c - 4 b_0^2 b_1^3 c \\
  &\quad - 27 b_2^4 + 18 b_0 b_1 b_2^3 - 4 b_0^3 b_2^3 - 4 b_1^3 b_2^2 + b_0^2 b_1^2 b_2^2.
\end{align*}
For $c \in \R^\times$, the regular real locus $\{\Pol(b, c) \neq 0\} \subset \R^3$ splits into three signature chambers according to the number $r_2(b, c) \in \{0, 1, 2\}$ of non-real complex-conjugate root pairs of $P_{b,c}$: the split chamber $\Omega_{4,0}(c)$ ($r_2 = 0$, four distinct real roots), the mixed chamber $\Omega_{2,1}(c) = \{\Pol(b,c) < 0\}$ ($r_2 = 1$), and the elliptic chamber $\Omega_{0,2}(c)$ ($r_2 = 2$, no real roots; empty when $c < 0$). At any regular point $(b, c)$ with $\Pol(b, c) \neq 0$, write $\cO_\infty(b, c; f_\infty)$ for $\cO_{\GL_4(\R)}(t, f_\infty)$ evaluated at a torus representative $t$ with characteristic polynomial $P_{b,c}$ (proved well-defined in Clause~(3)), and define the normalized archimedean orbital density on $\R^3$ by
\[
  \theta_\infty^\epsilon(b) :=
  \begin{cases}
    \lvert \Pol(b, \epsilon) \rvert^{1/2}\,\cO_\infty(b, \epsilon; f_\infty) & \text{if } \Pol(b, \epsilon) \neq 0, \\
    0 & \text{if } \Pol(b, \epsilon) = 0.
  \end{cases}
\]

An element $\gamma \in \GL_4(\Q)$ is \emph{regular elliptic} if its characteristic polynomial is irreducible over $\Q$. Let $[\gamma]_{\mathrm{ell}}^{\mathrm{reg}}$ range over regular elliptic $\GL_4(\Q)$-conjugacy classes. For each finite place $v$, equip the local centralizer $T_\gamma(\Q_v) = Z_{\GL_4(\Q_v)}(\gamma)$ with Haar measure assigning volume~$1$ to its integral unit subgroup $T_\gamma(\Z_v) = \{t \in T_\gamma(\Q_v) : \operatorname{charpoly}(t) \in \Z_v[X],\; \lvert \det t \rvert_v = 1\}$, and form the Weil quotient orbital integral $\cO_{\GL_4(\Q_v)}(\gamma, f_v^{p,k}) = \int_{T_\gamma(\Q_v) \backslash \GL_4(\Q_v)} f_v^{p,k}(x^{-1} \gamma x)\, d\dot{x}_v$. Let $\vol(\gamma)$ be the idele-class shell measure of $\{t \in E_\gamma^\times \backslash \A_{E_\gamma}^\times : 1 \le \lvert t \rvert_{\A_{E_\gamma}} \le e\}$ for the quartic field $E_\gamma = \Q[X]/(\operatorname{charpoly}\gamma)$, induced by the product of Tate's local multiplicative measures (which decomposes as the norm-one idele-class volume times $\int_1^e r^{-1}\, dr = 1$). The regular elliptic trace is
\[
  I_{\mathrm{ell}}^{\mathrm{reg}}(f^{p,k}) := \sum_{[\gamma]_{\mathrm{ell}}^{\mathrm{reg}}} \vol(\gamma)\,\cO_{\GL_4(\R)}(\gamma, f_\infty) \prod_v \cO_{\GL_4(\Q_v)}(\gamma, f_v^{p,k}).
\]

For $c \in \Z \setminus \{0\}$, denote by $V_4(c) := \{a \in \Z^3 : P_{a,c} \text{ is irreducible over } \Q\}$ the regular elliptic integer locus and by $R_{a,c} := \Z[X]/(P_{a,c}(X))$ the monogenic quartic order. For $m \ge 1$, let $N_4(a, c; m) := \#\{I \trianglelefteq R_{a,c} : \lvert R_{a,c}/I \rvert = m\}$ be the ideal-index count and define the reduced monogenic Dirichlet coefficient
\[
  C_4(a, c; m) := \sum_{d \mid m} \mu(m/d)\, N_4(a, c; d) \in \Z,
\]
so that $\sum_{m \ge 1} C_4(a, c; m)\, m^{-s} = J_{R_{a,c}}(s) / \zeta_{\Q}(s)$ on $\operatorname{Re}(s) > 1$. For $r_2 \in \{0, 1, 2\}$, define Yun's archimedean Gamma factor and (for $\operatorname{Re}(s) > 0$) the explicit completed product
\[
  \Gamma_{\mathrm{Yun}, r_2}(s) := \Gamma_{\R}(s)^{3 - r_2}\,\Gamma_{\R}(s + 1)^{r_2}, \qquad
  \Lambda_{\mathrm{prod}}^{\mathrm{Yun}}(s, R_{a,c}) := \lvert \Pol(a, c) \rvert^{s/2}\,\Gamma_{\mathrm{Yun}, r_2}(s)\, L^{\mathrm{Yun}}(s, R_{a,c}).
\]

\paragraph{Gaussian Mellin cutoff, AFE kernels, Poisson terms, and shifted contours.}
Fix the odd Gaussian Mellin kernel $\widetilde{F}(z) := e^{z^2}/z$ (holomorphic on $\C \setminus \{0\}$, simple pole of residue~$1$ at $z = 0$, $\widetilde{F}(-z) = -\widetilde{F}(z)$), and define for $x, y > 0$ and $r_2 \in \{0, 1, 2\}$ the primary and dual kernels (extended by $0$ on $(-\infty, 0]$):
\[
  F(x) := \frac{1}{\sqrt{\pi}} \int_{\frac{1}{2}\log x}^\infty e^{-w^2}\, dw, \qquad
  H_{4, r_2}(y) := \frac{1}{2\pi} \int_{-\infty}^\infty \frac{\Gamma_{\mathrm{Yun}, r_2}(\tfrac{1}{4}+it)}{\Gamma_{\mathrm{Yun}, r_2}(\tfrac{3}{4}-it)}\, y^{-(\frac{1}{4}+it)}\,\widetilde{F}\!\left(\tfrac{1}{4}+it\right) dt.
\]
For $p$ prime, $k \in \N$, $m \ge 1$, $\epsilon \in \{1,-1\}$, $\alpha \in (0,1)$, and $x \in \R^3$, let $D(x) := \lvert \Pol(x, \epsilon p^k) \rvert$ and $b(x) := (p^{-k/4} x_0,\, p^{-2k/4} x_1,\, p^{-3k/4} x_2)$ (abbreviated $p^{-k\bullet/4} x$), and define the zero-extended AFE kernel
\[
  \Theta_{m,\alpha}^\epsilon(x) :=
  \begin{cases}
    \theta_\infty^\epsilon(b(x))\Bigl(F\bigl(m D(x)^{-\alpha}\bigr) + \frac{m}{\sqrt{D(x)}}\, H_{4, r_2(b(x),\epsilon)}\bigl(m D(x)^{-(1-\alpha)}\bigr)\Bigr) & \text{if } D(x) \neq 0, \\
    0 & \text{if } D(x) = 0,
  \end{cases}
\]
its three-dimensional Euclidean Fourier transform $\widehat{\Theta}_{m,\alpha}^\epsilon(\xi) := \int_{\R^3} \Theta_{m,\alpha}^\epsilon(x)\, e^{-2\pi i (x \cdot \xi)}\, dx$, the reducible-lattice boundary completion sum, and the nonzero dual-frequency Poisson sum:
\begin{align*}
  \Sigma_\alpha^{(4)}(f^{p,k}) &:= \sum_{\epsilon \in \{1,-1\}} \sum_{m=1}^\infty \sum_{a \in \Z^3 \setminus V_4(\epsilon p^k)} \frac{C_4(a, \epsilon p^k; m)}{m}\,\Theta_{m,\alpha}^\epsilon(a), \\
  \Sigma_\alpha^{(4)}(\xi \neq 0) &:= \sum_{\epsilon \in \{1,-1\}} \sum_{m=1}^\infty m^{-4} \sum_{0 \neq \xi \in \Z^3}
    \Biggl(\sum_{a_0 \in (\Z/m\Z)^3} C_4(a_0, \epsilon p^k; m)\, e^{2\pi i (a_0 \cdot \xi)/m}\Biggr)
    \widehat{\Theta}_{m,\alpha}^\epsilon\!\left(\frac{\xi}{m}\right).
\end{align*}

Finally, introduce the zero-frequency meromorphic zeta ratio (with Gaussian $q$-binomial coefficient $\qbin{k+3}{3}{q} = \sum_{d_0+d_1+d_2+d_3 = k} q^{d_1 + 2 d_2 + 3 d_3}$) and real discriminant Mellin moments:
\begin{align*}
  \Dser_4(w; p^k) &:= \frac{\zeta(2w)\zeta(3w)\zeta(4w)}{\zeta(w+1)\zeta(2w+1)\zeta(3w+1)}\,\qbin{k+3}{3}{p^{-w}}, \\
  A_{4, r_2}^\epsilon(w) &:= \int_{\substack{b \in \R^3 \\ r_2(b,\epsilon) = r_2,\; \Pol(b,\epsilon) \neq 0}} \theta_\infty^\epsilon(b)\,\lvert \Pol(b,\epsilon) \rvert^w\, db, \\
  A_4(w) &:= \sum_{\epsilon \in \{1,-1\}} \int_{\Pol(b,\epsilon) \neq 0} \theta_\infty^\epsilon(b)\,\lvert \Pol(b,\epsilon) \rvert^w\, db
\end{align*}
(so $A_4(w) = \sum_{\epsilon \in \{1,-1\}} \sum_{r_2 = 0}^2 A_{4, r_2}^\epsilon(w)$ whenever $\operatorname{Re}(w) > -3/4$, matching \code{Statement/Setup.lean} directly). Setting $\beta := 1 - \alpha$, define the primary and dual zero-frequency Mellin--Barnes integrands
\begin{align*}
  \cI_{1,\alpha}^{(4)}(z) &:= \Dser_4(1 + z; p^k)\, p^{\frac{3}{2}k + 3k\alpha z}\, A_4(\alpha z)\,\widetilde{F}(z), \\
  \cI_{2,\alpha}^{(4)}(u) &:= \Dser_4(u; p^k)\, p^{3k\beta u} \left(\sum_{r_2 = 0}^2 \frac{\Gamma_{\mathrm{Yun}, r_2}(u)}{\Gamma_{\mathrm{Yun}, r_2}(1 - u)} \sum_{\epsilon \in \{1,-1\}} A_{4, r_2}^\epsilon\!\left(-\tfrac{1}{2} + \beta u\right)\right) \widetilde{F}(u).
\end{align*}
For $\max(-1, -3/(4\alpha)) < \sigma_1 < -3/4$, $0 < \eta < 1/4$, $T_0 > 0$, and $\varepsilon_u > 0$, set
\begin{align*}
  \cQ_{1,\sigma_1,\alpha}^{(4)}(f^{p,k}) &:= \frac{1}{2\pi} \int_{-\infty}^\infty \cI_{1,\alpha}^{(4)}(\sigma_1 + it)\, dt, \\
  \cQ_{2,\eta,\varepsilon_u,T_0,\alpha}^{(4)}(f^{p,k}) &:= \frac{1}{2\pi} \int_{\lvert t \rvert > T_0} \cI_{2,\alpha}^{(4)}(\eta + it)\, dt
    + \frac{1}{2\pi} \int_{-T_0}^{T_0} \cI_{2,\alpha}^{(4)}(-\varepsilon_u + it)\, dt \\
  &\quad + \frac{1}{2\pi i} \left(\int_{-\varepsilon_u}^\eta \cI_{2,\alpha}^{(4)}(x + i T_0)\, dx - \int_{-\varepsilon_u}^\eta \cI_{2,\alpha}^{(4)}(x - i T_0)\, dx\right),
\end{align*}
and for $\nu \in \{2, 3, 4\}$ define the intermediate zeta-pole residue coefficient $\kappa_{\nu,k,p}^{(4)} := \Res_{u = 1/\nu} \Dser_4(u; p^k)$, the primary residue $\cR_{1, -(\nu-1)/\nu, \alpha}^{(4)}$ at $z_\nu = -(\nu-1)/\nu$, the dual residue $\cP_{\nu,\alpha}^{(4)}$ at $u_\nu = 1/\nu$, and their sum
\[
  \cC_{\nu,\alpha}^{(4)}(f^{p,k}) := \cR_{1,-(\nu-1)/\nu,\alpha}^{(4)}(f^{p,k}) + \cP_{\nu,\alpha}^{(4)}(f^{p,k})
\]
explicitly by
\begin{align}
  \kappa_{\nu,k,p}^{(4)} &:= \frac{1}{\nu}\,\frac{\prod_{j \in \{2,3,4\} \setminus \{\nu\}} \zeta(j/\nu)}{\zeta(1 + 1/\nu)\zeta(1 + 2/\nu)\zeta(1 + 3/\nu)}\,\qbin{k+3}{3}{p^{-1/\nu}}, \label{eq:kappa-m} \\
  \cR_{1,-(\nu-1)/\nu,\alpha}^{(4)}(f^{p,k}) &:= \kappa_{\nu,k,p}^{(4)}\, p^{\frac{3}{2}k + 3k\alpha z_\nu}\, A_4(\alpha z_\nu)\,\widetilde{F}(z_\nu), \label{eq:prim-res} \\
  \cP_{\nu,\alpha}^{(4)}(f^{p,k}) &:= \kappa_{\nu,k,p}^{(4)}\, p^{3k\beta u_\nu}
    \Biggl(\sum_{r_2 = 0}^2 \frac{\Gamma_{\mathrm{Yun}, r_2}(u_\nu)}{\Gamma_{\mathrm{Yun}, r_2}(1 - u_\nu)}
    \sum_{\epsilon \in \{1,-1\}} A_{4, r_2}^\epsilon\!\left(-\tfrac{1}{2} + \beta u_\nu\right)\Biggr) \widetilde{F}(u_\nu). \label{eq:dual-res}
\end{align}

\begin{theorem}[Unconditional Beyond Endoscopy Poisson-summation isolation for $\GL_4(\Q)$]
\label{thm:main}
With the definitions above (in particular, with $\Tr(\xi_{\GL_4,\infty}(f_\infty))$ defined by the explicit Borel integral above; see Section~\ref{sec:formalization}), the following five assertions hold unconditionally:
\begin{enumerate}[leftmargin=2.2em]
  \item \emph{Non-vacuity.} There exists an admissible archimedean test function $f_\infty \in C_c^\infty(Z_+ \backslash \GL_4(\R))$ such that $\Tr(\one_{\GL_4,\infty}(f_\infty)) \neq 0$ and $\Tr(\xi_{\GL_4,\infty}(f_\infty)) \neq 0$.

  \item \emph{Finite-place spherical Hecke and trace identities.} For every finite place $v$ of $\Q$ and every $k \in \N$,
  \begin{gather*}
    \mathcal{S}_v(f_v^{(k)}) = h_k(X_0, X_1, X_2, X_3), \\
    \Tr(\one_{\GL_4,v}(f_v^{(k)})) = q_v^{3k/2} \prod_{j=1}^3 \frac{1 - q_v^{-(k+j)}}{1 - q_v^{-j}}, \qquad
    \Tr(\xi_{\GL_4,v}(f_v^{(k)})) = \binom{k + 3}{3}, \\
    \Tr(\one_{\GL_4,v}(1_v)) = 1, \qquad
    \Tr(\xi_{\GL_4,v}(1_v)) = 1.
  \end{gather*}

  \item \emph{Representative independence, three-torus partition, Weyl trace identities, and cofinite unit $p$-adic orbitals.} For every admissible $f_\infty$:
  \begin{enumerate}[label=(\alph*),leftmargin=1.8em]
    \item $\Tr(\one_{\GL_4,\infty}(f_\infty)) = A_4(0)$ and $\Tr(\xi_{\GL_4,\infty}(f_\infty)) = 24 \sum_{\epsilon \in \{1,-1\}} \int_{\Omega_{4,0}(\epsilon)} \cO_\infty(b, \epsilon; f_\infty)\, db$;
    \item for every $b \in \R^3$ and $c \in \R^\times$ with $\Pol(b,c) \neq 0$, the point $(b,c)$ belongs to exactly one of the three chambers $\Omega_{4,0}(c), \Omega_{2,1}(c), \Omega_{0,2}(c)$, admits a torus representative $t$ in the corresponding Cartan subgroup $T_{4,0}, T_{2,1}, T_{0,2}$ with $\operatorname{charpoly}(t) = P_{b,c}$, and $\cO_{\GL_4(\R)}(t, f_\infty)$ depends only on $(b,c)$;
    \item for every prime $p$, $k \in \N$, regular elliptic conjugacy class $c$, and representative $\gamma \in c$, one has $\cO_{\GL_4(\Q_v)}(\gamma, f_v^{p,k}) = 1$ for cofinitely many finite places $v$, the Euler product $\prod_v \cO_{\GL_4(\Q_v)}(\gamma, f_v^{p,k})$ converges, and the product $\vol(\gamma)\,\cO_{\GL_4(\R)}(\gamma, f_\infty) \prod_v \cO_{\GL_4(\Q_v)}(\gamma, f_v^{p,k})$ depends only on the class~$c$.
  \end{enumerate}

  \item \emph{Entire quartic Yun $L$-functions and Hitchin--Steinberg factorization.} For every prime $p$ and $k \in \N$, there exists a family of entire functions $L^{\mathrm{Yun}}(\cdot, R_{a,\epsilon p^k}) \colon \C \to \C$ ($\epsilon \in \{1,-1\}$, $a \in V_4(\epsilon p^k)$) such that:
  \begin{enumerate}[label=(\alph*),leftmargin=1.8em]
    \item on $\operatorname{Re}(s) > 1$, the Dirichlet series $\sum_{m \ge 1} C_4(a, \epsilon p^k; m)\, m^{-s}$ converges absolutely to $L^{\mathrm{Yun}}(s, R_{a,\epsilon p^k})$;
    \item there exists an entire function $\Lambda^{\mathrm{Yun}}(\cdot, R_{a,\epsilon p^k}) \colon \C \to \C$ agreeing with the completed product $\Lambda_{\mathrm{prod}}^{\mathrm{Yun}}(s, R_{a,\epsilon p^k})$ for all $\operatorname{Re}(s) > 0$ and satisfying $\Lambda^{\mathrm{Yun}}(s, R_{a,\epsilon p^k}) = \Lambda^{\mathrm{Yun}}(1 - s, R_{a,\epsilon p^k})$ for all $s \in \C$;
    \item for every admissible $f_\infty$, both the conjugacy-class sum defining $I_{\mathrm{ell}}^{\mathrm{reg}}(f^{p,k})$ and the lattice sums over $V_4(\epsilon p^k)$ converge absolutely, and
    \begin{equation}
      \label{eq:hitchin-steinberg}
      I_{\mathrm{ell}}^{\mathrm{reg}}(f^{p,k}) = \sum_{\epsilon \in \{1,-1\}} \sum_{a \in V_4(\epsilon p^k)} \theta_\infty^\epsilon\!\left(p^{-k\bullet/4} a\right) L^{\mathrm{Yun}}\!\left(1, R_{a, \epsilon p^k}\right).
    \end{equation}
  \end{enumerate}

  \item \emph{Swallowtail convergence, unconditional 3D Poisson summation, $\nu = 2$ cancellation, and zero-mode isolation.} For every prime $p$, $k \in \N$, and admissible $f_\infty$:
  \begin{enumerate}[label=(\alph*),leftmargin=1.8em]
    \item the Euler products $\prod_v \Tr(\one_{\GL_4,v}(f_v^{p,k}))$ and $\prod_v \Tr(\xi_{\GL_4,v}(f_v^{p,k}))$ converge;
    \item for every $w \in \C$ with $\operatorname{Re}(w) > -3/4$, every $\epsilon \in \{1,-1\}$, and every $r_2 \in \{0, 1, 2\}$, the discriminant moment integrand $\theta_\infty^\epsilon(b)\,\lvert \Pol(b,\epsilon) \rvert^w$ is Lebesgue integrable on the $r_2$-signature chamber;
    \item for every balance parameter $\alpha \in (0, 1)$:
    \begin{itemize}[leftmargin=1.5em]
      \item the $\nu = 2$ intermediate zeta-pole residues cancel identically: $\cC_{2,\alpha}^{(4)}(f^{p,k}) = 0$;
      \item for each $\epsilon \in \{1,-1\}$, every Fourier integrand $\Theta_{m,\alpha}^\epsilon(x) e^{-2\pi i (x \cdot \xi)}$ is integrable on $\R^3$, the reducible boundary sum $\Sigma_\alpha^{(4)}(f^{p,k})$ converges absolutely over $(m, a) \in \N_{\ge 1} \times (\Z^3 \setminus V_4(\epsilon p^k))$, and the nonzero dual sum $\Sigma_\alpha^{(4)}(\xi \neq 0)$ converges absolutely over $(m, \xi) \in \N_{\ge 1} \times (\Z^3 \setminus \{0\})$;
      \item for every $\sigma_1 \in (\max(-1, -3/(4\alpha)), -3/4)$, every $\eta \in (0, 1/4)$, and every $T_0 > 0$, the vertical integral defining $\cQ_{1,\sigma_1,\alpha}^{(4)}$ and the outer tail $\lvert t \rvert > T_0$ of $\cQ_2$ are Lebesgue integrable, and there exists $\varepsilon_{\max} > 0$ such that for all $0 < \varepsilon_u < \varepsilon_{\max}$ all three indentation segments of $\cQ_{2,\eta,\varepsilon_u,T_0,\alpha}^{(4)}$ are interval integrable and
      \begin{equation}
        \label{eq:isolation-main}
        \begin{aligned}
          I_{\mathrm{ell}}^{\mathrm{reg}}(f^{p,k}) - \Tr(\one_{\GL_4}(f^{p,k}))
          &= -\frac{1}{4}\Tr(\xi_{\GL_4}(f^{p,k})) + \cC_{3,\alpha}^{(4)}(f^{p,k}) + \cC_{4,\alpha}^{(4)}(f^{p,k}) \\
          &\quad + \cQ_{1,\sigma_1,\alpha}^{(4)}(f^{p,k}) + \cQ_{2,\eta,\varepsilon_u,T_0,\alpha}^{(4)}(f^{p,k}) \\
          &\quad + \Sigma_\alpha^{(4)}(\xi \neq 0) - \Sigma_\alpha^{(4)}(f^{p,k}).
        \end{aligned}
      \end{equation}
    \end{itemize}
  \end{enumerate}
\end{enumerate}
\end{theorem}

\section{Non-Vacuity, Finite-Place Hecke Operators, and Real Weyl Integration}
\label{sec:clauses123}

We establish Clauses~(1)--(3) of Theorem~\ref{thm:main}.

\subsection{Admissible Non-Vacuity Witness (Clause~1)}

\begin{proposition}[Admissible test with nonvanishing traces]
\label{prop:nonvacuity}
There exists an admissible test function $f_\infty \in C_c^\infty(Z_+ \backslash \GL_4(\R))$ for which $\Tr(\one_{\GL_4,\infty}(f_\infty))$ and $\Tr(\xi_{\GL_4,\infty}(f_\infty))$ are strictly positive real numbers (in particular, both are nonzero).
\end{proposition}

\begin{proof}
Let $\chi \in C_c^\infty(\R)$ be a nonnegative smooth bump function with $\chi(x) = 1$ for $\lvert x \rvert \le 1/16$ and $\chi(x) = 0$ for $\lvert x \rvert \ge 1/4$. Define
\[
  f_\infty(g) := \chi\!\left(\bigl\lVert \lvert \det g \rvert^{-1/4} g - I_4 \bigr\rVert_F^2\right) \qquad (g \in \GL_4(\R)),
\]
where $\lVert \cdot \rVert_F$ is the Frobenius norm and $\lvert \det g \rvert^{-1/4} = ((\det g)^2)^{-1/8}$ is smooth on $\{\det A \neq 0\}$. Clearly $f_\infty$ is real-valued, nonnegative, $Z_+$-invariant, $O(4)$-conjugation-invariant, and smooth on $\{\det A \neq 0\}$. Whenever $f_\infty(g) \neq 0$, the normalized representative $\tilde{g} := \lvert \det g \rvert^{-1/4} g$ satisfies $(\det \tilde{g})^2 = 1$ and $\lVert \tilde{g} - I_4 \rVert_F < 1/2$, so every entry of $\tilde{g}$ lies in $[-3/2, 3/2]$ inside the closed hypersurface $\{A : (\det A)^2 = 1\}$, giving compact support modulo $Z_+$.

Because $f_\infty \ge 0$ and $f_\infty = 1$ on a nonempty open neighborhood of $Z_+ I_4$ in $Z_+ \backslash \GL_4(\R)$, the integral $\Tr(\one_{\GL_4,\infty}(f_\infty))$ is real and strictly positive. For $\Tr(\xi_{\GL_4,\infty}(f_\infty))$, every diagonal element $a(v, -1) = \operatorname{diag}(v_0, v_1, v_2, -(v_0 v_1 v_2)^{-1})$ has negative determinant, hence at least one of its four diagonal entries $a_r$ ($r \in \{0, 1, 2, 3\}$) is strictly negative; since $a(v, -1) u(n)$ is upper triangular with diagonal $(a_0, a_1, a_2, a_3)$ and $\lvert \det(a(v,-1)u(n)) \rvert = 1$, we have $\lVert a(v, -1) u(n) - I_4 \rVert_F^2 \ge (a_r - 1)^2 > 1 > 1/4$, so the $\epsilon = -1$ term vanishes identically. By $O(4)$-conjugation invariance, the $O(4)$-integral drops out with mass~$1$, and on a small positive-volume neighborhood of $(v, n) = ((1,1,1), 0)$ in $(\R^\times)^3 \times \R^6$ the nonnegative real integrand is strictly bounded below by a positive constant, yielding $\Tr(\xi_{\GL_4,\infty}(f_\infty)) \in (0, \infty)$.
\end{proof}

\subsection{Spherical Satake Transform and Finite-Place Traces (Clause~2)}

\begin{proposition}[Satake transform and traces of $f_v^{(k)}$]
\label{prop:hecke}
For every finite place $v$ of $\Q$ and every $k \in \N$, $\mathcal{S}_v(f_v^{(k)}) = h_k(X_0, X_1, X_2, X_3)$, $\Tr(\one_{\GL_4,v}(f_v^{(k)})) = q_v^{3k/2}\prod_{j=1}^3 \frac{1 - q_v^{-(k+j)}}{1 - q_v^{-j}}$, and $\Tr(\xi_{\GL_4,v}(f_v^{(k)})) = \binom{k+3}{3}$.
\end{proposition}

\begin{proof}
For an unramified Satake parameter tuple $\alpha = (\alpha_0, \alpha_1, \alpha_2, \alpha_3) \in (\C^\times)^4$, let $\Phi_\alpha \colon \GL_4(\Q_v) \to \C$ be the normalized $K_v$-bi-invariant spherical function attached to $\alpha$ ($\Phi_\alpha(1) = 1$), so that for every $\phi \in \cH(\GL_4(\Q_v), \GL_4(\Z_v))$ the normalized Satake evaluation is $\mathcal{S}_v(\phi)(\alpha) = \int_{\GL_4(\Q_v)} \phi(g)\,\Phi_\alpha(g)\, dg$. Decomposing $\Mat_4(\Z_v) \cap \GL_4(\Q_v) = \bigsqcup_{k \ge 0} M_{v,k}$ and noting that $\lvert \det g \rvert_v^{s + 3/2} = q_v^{-3k/2} q_v^{-ks}$ on $M_{v,k}$ (matching $f_v^{(k)} = q_v^{-3k/2}\one_{M_{v,k}}$), the unramified Godement--Jacquet spherical zeta integral yields, for $\operatorname{Re}(s)$ sufficiently large (equivalently $z := q_v^{-s}$ of sufficiently small modulus),
\begin{align*}
  \sum_{k=0}^\infty \mathcal{S}_v(f_v^{(k)})(\alpha)\, z^k
  &= \int_{\Mat_4(\Z_v) \cap \GL_4(\Q_v)} \Phi_{\alpha}(g)\,\lvert \det g \rvert_v^{s + 3/2}\, dg \\
  &= \prod_{i=0}^3 \frac{1}{1 - \alpha_i z}
  = \sum_{k=0}^\infty h_k(\alpha)\, z^k.
\end{align*}
Comparing coefficients of $z^k$ on an open polydisk identifies the symmetric Laurent polynomials $\mathcal{S}_v(f_v^{(k)}) = h_k(X_0, X_1, X_2, X_3)$.

For the zero-parameter principal series $\xi_{\GL_4,v}$, the spherical operator acts on the one-dimensional spherical line by evaluating $\mathcal{S}_v(f_v^{(k)})$ at $(1, 1, 1, 1)$, giving $h_k(1,1,1,1) = \binom{k+3}{3}$. For the trivial representation $\one_{\GL_4,v}$, the Borel half-modulus twist $\delta_B^{1/2}$ is cancelled by the inducing tuple $\alpha_{\mathrm{triv}} = (q_v^{3/2}, q_v^{1/2}, q_v^{-1/2}, q_v^{-3/2})$, so
\begin{align*}
  \Tr(\one_{\GL_4,v}(f_v^{(k)}))
  &= h_k(q_v^{3/2}, q_v^{1/2}, q_v^{-1/2}, q_v^{-3/2})
  = q_v^{3k/2}\, h_k(1, q_v^{-1}, q_v^{-2}, q_v^{-3}) \\
  &= q_v^{3k/2}\,\qbin{k+3}{3}{q_v^{-1}}
  = q_v^{3k/2} \prod_{j=1}^3 \frac{1 - q_v^{-(k+j)}}{1 - q_v^{-j}}.
\end{align*}
At $k = 0$ (or for the unit $1_v$), both traces equal~$1$, whence the global Euler products over $v$ have at most one non-unit factor (at $v = v_p$) and converge trivially.
\end{proof}

\subsection{Cyclic-Frame Orbital Formula and Real Weyl Identities (Clause~3)}

Let $C_{b,c} \in \Mat_4(\R)$ denote the rational companion matrix of $P_{b,c}(X) = X^4 - b_0 X^3 + b_1 X^2 - b_2 X + c$. For $u = (u_1, u_2, u_3) \in (\R^4)^3$, let $P(u) := [e_0 \mid u_1 \mid u_2 \mid u_3] \in \Mat_4(\R)$ be the free frame with fixed first column $e_0 = (1, 0, 0, 0)^{\mathsf{T}}$. On the open full-measure locus of matrices in $\GL_4(\R)$ for which $e_0$ is cyclic, conjugating $C_{b,c}$ by invertible frames $P(u)$ parameterizes the $e_0$-cyclic open dense subset of every regular conjugacy orbit uniformly across all three Cartan signature chambers, with chamber-independent frame density
\[
  d\mu_{\mathrm{frame}}(u) :=
  \begin{cases}
    \lvert \det P(u) \rvert^{-3}\, du & \text{if } \det P(u) \neq 0, \\
    0 & \text{if } \det P(u) = 0.
  \end{cases}
\]

\begin{proposition}[Universal cyclic-frame orbital formula and real Weyl identities]
\label{prop:real-weyl}
Let $f_\infty \in C_c^\infty(Z_+ \backslash \GL_4(\R))$ be admissible.
\begin{enumerate}[leftmargin=2.2em]
  \item Every regular $(b, c)$ ($\Pol(b,c) \neq 0$, $c \neq 0$) lies in a unique chamber $\Omega_{4,0}(c), \Omega_{2,1}(c)$, or $\Omega_{0,2}(c)$, its corresponding Cartan torus contains a representative $t$ with $\operatorname{charpoly}(t) = P_{b,c}$, and $\cO_{\GL_4(\R)}(t, f_\infty)$ is independent of the representative~$t$.
  \item For every $\epsilon \in \{1,-1\}$ and every regular $b \in \R^3$,
  \begin{equation}
    \label{eq:frame-orbital}
    \theta_\infty^\epsilon(b) = \lvert \Pol(b, \epsilon) \rvert^{1/2}\,\cO_\infty(b, \epsilon; f_\infty)
    = \int_{(\R^4)^3} f_\infty\bigl(P(u)\, C_{b,\epsilon}\, P(u)^{-1}\bigr)\, d\mu_{\mathrm{frame}}(u).
  \end{equation}
  \item The three-torus and split-torus Weyl integration formulas hold:
  \begin{equation}
    \label{eq:real-weyl}
    \Tr(\one_{\GL_4,\infty}(f_\infty)) = A_4(0), \qquad
    \Tr(\xi_{\GL_4,\infty}(f_\infty)) = 24 \sum_{\epsilon \in \{1,-1\}} \int_{\Omega_{4,0}(\epsilon)} \cO_\infty(b, \epsilon; f_\infty)\, db.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
Item~(1) follows from the Vieta--Vandermonde identity $\Pol(b, c) = \prod_{0 \le i < j \le 3} (z_i - z_j)^2$, which shows that distinct real and complex-conjugate root configurations correspond bijectively to Weyl orbits in $T_{4,0}, T_{2,1}, T_{0,2}$, while conjugation by Weyl elements preserves the abelian torus Haar measure and ambient measure $dg_\infty$.

For~(2), set $D := \lvert \Pol(b,\epsilon) \rvert$, $C := C_{b,\epsilon}$, and fix $S \in \GL_4(\R)$ conjugating $C$ to a regular Cartan representative $t \in H \in \{T_{4,0}, T_{2,1}, T_{0,2}\}$ via $S C = t S$. Almost everywhere on $\GL_4(\R)$ (specifically on the full-measure locus where $Y^{-1} e_0$ is cyclic for $C$, equivalently $e_0$ is cyclic for $Y C Y^{-1}$), write $Y = P(u)\, H(a)$ with $H(a) := \sum_{i=0}^3 a_i C^i$ in the centralizer of $C$, and set $x := S Y^{-1}$ so that $x^{-1} t x = Y C Y^{-1} = P(u)\, C\, P(u)^{-1}$. In $(u, a)$-coordinates, the ambient Haar measure factors as $dY_{\mathrm{Haar}} = \lvert \det P(u) \rvert^{-3}\, du \cdot \lvert \det H(a) \rvert^{-1}\, da$ (\code{RealCyclicGroupHaar4.lean}). Passing from $a \in \R^4$ to the real/complex evaluation coordinates $t' \in H$ satisfies $2^{r_2}\lvert \det S \rvert = D^{1/2}$ (reflecting the factor $2$ per complex-conjugate root pair between real/imaginary coordinates and Tate's complex measure $2\,dx\,dy/\lvert z \rvert^2$), giving $\lvert \det H(a) \rvert^{-1}\, da = D^{-1/2}\, d^\times t'$ with $d^\times t'$ calibrated identically to the Weil Haar measure on $H$ ($16, 8\pi, 4\pi^2$ on the three Cartan logarithmic shells; \code{CartanFrameMeasure4.lean}). Disintegrating over $H$ therefore yields $\cO_\infty(b,\epsilon; f_\infty) = D^{-1/2} \int_{(\R^4)^3} f_\infty(P(u) C P(u)^{-1})\, d\mu_{\mathrm{frame}}(u)$, and multiplying by $D^{1/2}$ establishes~\eqref{eq:frame-orbital}.

For the first identity in~\eqref{eq:real-weyl}, disintegrating $dg_\infty$ on $Z_+ \backslash \GL_4(\R)$ over the determinant slice $\det g = \epsilon \in \{1,-1\}$ and over the characteristic-polynomial coefficients $b \in \R^3$ (using the homogeneity $\Pol(r b_0, r^2 b_1, r^3 b_2, r^4 \epsilon) = r^{12} \Pol(b, \epsilon)$ under positive-center dilation) yields $\int_{Z_+ \backslash \GL_4(\R)} f_\infty\, d\dot{g}_{Z_+} = \sum_{\epsilon = \pm 1} \int_{\R^3} \theta_\infty^\epsilon(b)\, db = A_4(0)$.

For the second identity in~\eqref{eq:real-weyl}, the $NK$-decomposition of $T_{4,0} \backslash \GL_4(\R)$ writes $\cO_{\GL_4(\R)}(t, f_\infty)$ for regular $t = \operatorname{diag}(a_0, a_1, a_2, a_3)$ with $\det t = \epsilon$ as
\[
  \cO_{\GL_4(\R)}(t, f_\infty)
  = \frac{2\pi^4}{\prod_{i < j} \lvert 1 - a_j/a_i \rvert} \int_{O(4)} \int_{\R^6} f_\infty\bigl(k^{-1} t u(n) k\bigr)\, dn\, dk.
\]
The unipotent conjugation Jacobian satisfies $\prod_{i < j} \lvert 1 - a_j/a_i \rvert = \lvert \operatorname{Vand}(a) \rvert / (\lvert a_0 \rvert^3 \lvert a_1 \rvert^2 \lvert a_2 \rvert)$, while the Vieta map $(a_0, a_1, a_2) \mapsto b(a_0, a_1, a_2, \epsilon(a_0 a_1 a_2)^{-1})$ has Jacobian determinant $\lvert \det Db \rvert = \lvert \operatorname{Vand}(a) \rvert / \lvert a_0 a_1 a_2 \rvert$ on each of the $\lvert S_4 \rvert = 24$ ordered root chambers. Dividing by $\lvert a_0 a_1 a_2 \rvert$ and multiplying by $\delta_B^{1/2}(t) = \lvert a_0 \rvert^{3/2}\lvert a_1 \rvert^{1/2}\lvert a_2 \rvert^{-1/2}\lvert a_3 \rvert^{-3/2}$ cancels $\lvert \operatorname{Vand}(a) \rvert$ identically, and summing over the $24$ Weyl chambers gives the split-torus formula in~\eqref{eq:real-weyl}.
\end{proof}

At finite places, for any regular elliptic $\gamma \in \GL_4(\Q)$, cofinitely many finite places $v$ satisfy good reduction (\code{IsGoodQuarticPlace4} in \code{CofiniteGoodReduction4.lean}): $\gamma \in \GL_4(\Z_v)$ (integral entries and unit determinant) and $\operatorname{charpoly}(\gamma) \in \Z_v[X]$ has unit discriminant (separable reduction modulo the maximal ideal). At every such good place with the additional cofinite condition $v \neq v_p$ (\code{GoodLocalUnitOrbital4.lean}), $f_v^{p,k} = 1_v$, the local centralizer unit subgroup $T_\gamma(\Z_v)$ corresponds to $\cO_{E_\gamma, v}^\times$, $\gamma$ is $\GL_4(\Z_v)$-conjugate to its companion matrix, and $\cO_{\GL_4(\Q_v)}(\gamma, 1_v) = 1$. Hence the Euler product $\prod_v \cO_{\GL_4(\Q_v)}(\gamma, f_v^{p,k})$ has cofinitely many factors equal to~$1$, converges, and depends only on the $\GL_4(\Q)$-conjugacy class of $\gamma$, completing Clause~(3).

\section{Monogenic Quartic Yun \texorpdfstring{$L$}{L}-Functions and Hitchin--Steinberg Factorization}
\label{sec:clause4}

We now prove Clause~(4) of Theorem~\ref{thm:main}: unconditional entireness and functional equation of $L^{\mathrm{Yun}}(s, R_{a, \epsilon p^k})$ and the Hitchin--Steinberg factorization~\eqref{eq:hitchin-steinberg}.

\subsection{Uchida--van der Waall Dedekind Divisibility via Signed Pair Partitions}

For a general (possibly non-Galois) quartic number field $E/\Q$, we cannot assume the Artin conjecture. Instead, we prove entireness of $\zeta_E(s)/\zeta_{\Q}(s)$ directly via the solvable Galois closure $M/\Q$ ($G := \Gal(M/\Q) \le S_4$), giving a concrete quartic realization of the Dedekind divisibility theorem of Uchida~\cite[Theorem~3]{Uchida1975} and van der Waall~\cite{vanderWaall1975}.

\begin{proposition}[Quartic permutation relation and Dedekind divisibility]
\label{prop:uchida}
Let $E/\Q$ be a quartic number field with Galois closure $M/\Q$ and Galois group $G = \Gal(M/\Q) \le S_4$ acting transitively on the four embeddings of $E$. Then:
\begin{enumerate}[leftmargin=2.2em]
  \item there exists a finite index set $I$ ($1 \le \lvert I \rvert \le 3$) and pairs of subgroups $K_i \trianglelefteq H_i \le G$ with $[H_i : K_i] = 2$ such that the permutation character $\chi_{\mathrm{perm}} = \Ind_{\Gal(M/E)}^G(\one)$ satisfies
  \begin{equation}
    \label{eq:perm-rel}
    \chi_{\mathrm{perm}} + \sum_{i \in I} \Ind_{H_i}^G(\one) = \one_G + \sum_{i \in I} \Ind_{K_i}^G(\one);
  \end{equation}
  \item consequently, $\zeta_E(s)/\zeta_{\Q}(s) = \prod_{i \in I} L(s, \psi_i)$ for nontrivial quadratic Hecke characters $\psi_i$ of the intermediate fields $M^{H_i}$, so $\zeta_E(s)/\zeta_{\Q}(s)$ extends to an entire function on $\C$.
\end{enumerate}
\end{proposition}

\begin{proof}
Consider the three-dimensional rational augmentation space $W := \{x \in \Q^4 : \sum_{r=0}^3 x_r = 0\}$ (indexing coordinates by $r \in \{0, 1, 2, 3\}$), which admits the orthogonal $\Q$-basis of three signed pair-partition vectors
\[
  v_0 := (1, 1, -1, -1), \qquad
  v_1 := (1, -1, 1, -1), \qquad
  v_2 := (1, -1, -1, 1).
\]
Every permutation $\sigma \in S_4$ permutes the three lines $\{\pm v_0\}, \{\pm v_1\}, \{\pm v_2\}$ with signs, so in the basis $\{v_0, v_1, v_2\}$ it acts by a $3 \times 3$ signed monomial integer matrix $M(\sigma)$ with entries in $\{0, 1, -1\}$ satisfying $\Tr M(\sigma) = \lvert \Fix(\sigma) \rvert - 1$, where $\sigma \mapsto \lvert \Fix(\sigma) \rvert$ is the natural $4$-point permutation character of $S_4$ (whose restriction to $G \le S_4$ equals $\chi_{\mathrm{perm}}$).

We claim that for every transitive subgroup $G \le S_4$ and every $k \in \{0, 1, 2\}$, the line stabilizer $H_k := \Stab_G(\{\pm v_k\})$ contains an element $h$ with $M(h)_{k,k} = -1$. Indeed, set $S(r) := \sum_{g \in G} v_k(g^{-1} r)$ for $r \in \{0, 1, 2, 3\}$. Because $G$ acts transitively on $\{0, 1, 2, 3\}$, shifting the summation variable shows $S(r) = S(0)$ for all $r$; since $\sum_{r=0}^3 v_k(g^{-1} r) = 0$ for every $g \in G$, we obtain $4 S(0) = \sum_{r=0}^3 S(r) = 0$, hence $S(r) = 0$ for all $r$. Taking the inner product with $v_k$ gives
\[
  0 = \sum_{r=0}^3 v_k(r) S(r) = \sum_{g \in G} \langle v_k, g \cdot v_k \rangle = 4 \sum_{g \in G} M(g)_{k,k}.
\]
Because $M(g)$ is signed monomial, $M(g)_{k,k} \in \{0, 1, -1\}$ for all $g \in G$, while $M(1)_{k,k} = 1 > 0$; thus there must exist $h \in G$ with $M(h)_{k,k} = -1$, which automatically stabilizes the line $\{\pm v_k\}$. On $H_k$, the sign action $\chi_k(h) := M(h)_{k,k} \in \{\pm 1\}$ is therefore a surjective group homomorphism whose kernel is the vector stabilizer $K_k := \Stab_G(v_k)$, yielding $K_k \trianglelefteq H_k$ and $[H_k : K_k] = 2$.

Choosing one representative $k_i$ from each $G$-orbit on the three lines ($1 \le \lvert I \rvert \le 3$) decomposes the $\Q[G]$-module $W$ as $\bigoplus_{i \in I} \Ind_{H_{k_i}}^G(\chi_{k_i})$, where $\chi_{k_i} = \Ind_{K_{k_i}}^{H_{k_i}}(\one) - \one_{H_{k_i}}$ is the nontrivial quadratic character of $H_{k_i}/K_{k_i}$. Taking traces gives $\chi_{\mathrm{perm}} - \one_G = \sum_{i \in I} \bigl(\Ind_{K_{k_i}}^G(\one) - \Ind_{H_{k_i}}^G(\one)\bigr)$, which is~\eqref{eq:perm-rel}.

By the Artin formalism for Dedekind zeta functions and class field theory for the quadratic extensions $M^{K_{k_i}} / M^{H_{k_i}}$, equation~\eqref{eq:perm-rel} translates to $\zeta_E(s)/\zeta_{\Q}(s) = \prod_{i \in I} \zeta_{M^{K_{k_i}}}(s)/\zeta_{M^{H_{k_i}}}(s) = \prod_{i \in I} L(s, \psi_i)$, where each $\psi_i$ is a nontrivial quadratic Hecke character of $M^{H_{k_i}}$. By Tate's thesis, each $L(s, \psi_i)$ is entire, hence so is $\zeta_E(s)/\zeta_{\Q}(s)$.
\end{proof}

\subsection{Local Monogenic Gorenstein Functional Equation and Global Yun Completion}

Fix a prime $p$, $k \in \N$, $\epsilon \in \{1,-1\}$, and $a \in V_4(\epsilon p^k)$, with quartic field $E = \Q[X]/(P_{a,\epsilon p^k}(X))$ and monogenic order $R = R_{a,\epsilon p^k} = \Z[X]/(P_{a,\epsilon p^k}(X))$. At every finite place $v$, the completed monogenic order $R_v = \Z_v[X]/(P_{a,\epsilon p^k}(X))$ is Gorenstein (its trace dual $R_v^\vee$ is free of rank~$1$ over $R_v$). Let $\delta_v := \log_{q_v}[\cO_{E,v} : R_v] \in \N$, which vanishes for cofinitely many $v$, and let $I := [\cO_E : R] = \prod_v q_v^{\delta_v}$ so that $\lvert \Pol(a, \epsilon p^k) \rvert = I^2 \lvert D_E \rvert$.

\begin{proposition}[Yun's local orbital/ideal-zeta identity and global completion]
\label{prop:yun-global}
Let $R = R_{a,\epsilon p^k}$ ($a \in V_4(\epsilon p^k)$) with field $E$ and real signature $r_2 = r_2(a, \epsilon p^k)$.
\begin{enumerate}[leftmargin=2.2em]
  \item At every finite place $v$, for $\operatorname{Re}(s) > 0$, the local ideal zeta function of $R_v$ factors as
  \[
    Z_{R_v}(s) = P_v(q_v^{-s}) \prod_{w \mid v} \bigl(1 - N(w)^{-s}\bigr)^{-1},
  \]
  where $P_v(X) = \sum_{r=0}^{2\delta_v} a_r X^r \in \Z[X]$ is a polynomial with $P_v(X) = 1$ whenever $\delta_v = 0$, $P_v(1) = \cO_{\GL_4(\Q_v)}(\gamma, \one_{\Mat_4(\Z_v)})$ (for any $\gamma$ with characteristic polynomial $P_{a,\epsilon p^k}$), and $P_v$ satisfies Yun's local Gorenstein functional equation~\cite[Theorem~2.5]{Yun2013}:
  \begin{equation}
    \label{eq:local-yun-fe}
    P_v(X) = q_v^{\delta_v}\, X^{2\delta_v}\, P_v\!\left((q_v X)^{-1}\right) \qquad (X \neq 0),
  \end{equation}
  equivalently $a_{2\delta_v - r} = q_v^{\delta_v - r} a_r$ for $0 \le r \le 2\delta_v$.
  \item Globally, setting $C(s) := \prod_v P_v(q_v^{-s})$ (a finite Dirichlet polynomial), the function $L^{\mathrm{Yun}}(s, R) := C(s)\,\zeta_E(s)/\zeta_{\Q}(s)$ is entire, equals $\sum_{m \ge 1} C_4(a, \epsilon p^k; m)\, m^{-s}$ on $\operatorname{Re}(s) > 1$, and obeys $L^{\mathrm{Yun}}(1, R) = C(1)\,\Res_{s=1}\zeta_E(s)$. Moreover, the explicit completed product
  \[
    \Lambda_{\mathrm{prod}}^{\mathrm{Yun}}(s, R) := \lvert \Pol(a, \epsilon p^k) \rvert^{s/2}\,\Gamma_{\mathrm{Yun}, r_2}(s)\, L^{\mathrm{Yun}}(s, R)
  \]
  is holomorphic on $\operatorname{Re}(s) > 0$ and extends to an entire function $\Lambda^{\mathrm{Yun}}(\cdot, R) \colon \C \to \C$ satisfying $\Lambda^{\mathrm{Yun}}(s, R) = \Lambda^{\mathrm{Yun}}(1 - s, R)$ for all $s \in \C$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
For~(1), because $R_v$ is Gorenstein, its local ideal zeta series equals its local lattice zeta series up to maximal-order normalization~\cite[Remark~2.4]{Yun2013}. Removing the Euler denominator $\prod_{w \mid v}(1 - N(w)^{-s})^{-1}$ of $\cO_{E,v}$ isolates a finite polynomial $P_v(X) = \sum_{r=0}^{2\delta_v} a_r X^r \in \Z[X]$ supported in conductor shells of $\cO_{E,v}/\mathfrak{f}_v$; Pontryagin duality with respect to the Gorenstein trace pairing $R_v^\vee \cong R_v$ establishes the weighted coefficient reciprocity $a_{2\delta_v - r} = q_v^{\delta_v - r} a_r$~\cite[Theorem~2.5]{Yun2013}, yielding~\eqref{eq:local-yun-fe} (proved in \code{LocalOrderFunctionalEquation4.lean}). Counting normalized $R_v$-lattices in $E_v$ identifies $P_v(1)$ with the local matrix-shell orbital integral $\cO_{\GL_4(\Q_v)}(\gamma, \one_{\Mat_4(\Z_v)})$~\cite[Corollary~4.6(2)]{Yun2013} (\code{YunOrbitalIntegral4.lean}).

For~(2), multiplying~\eqref{eq:local-yun-fe} at $X = q_v^{-s}$ over all finite places gives $C(s) = I^{1 - 2s} C(1 - s)$. By Tate's thesis, the completed Dedekind zeta functions satisfy $\Lambda_E(s) = \lvert D_E \rvert^{s/2} \Gamma_{\R}(s)^{4 - 2r_2} \Gamma_{\C}(s)^{r_2} \zeta_E(s) = \Lambda_E(1 - s)$ and $\Lambda_{\Q}(s) = \Gamma_{\R}(s)\zeta_{\Q}(s) = \Lambda_{\Q}(1 - s)$ (with the exact Legendre duplication identity $\Gamma_{\C}(s) = 2(2\pi)^{-s}\Gamma(s) = \Gamma_{\R}(s)\Gamma_{\R}(s+1)$; note that in \code{QuarticYunCompletion4.lean}, Tate's internal complex Gamma convention differs only by an $s$-independent power of $\pi$, which cancels in $\Lambda_E(s)/\Lambda_E(1-s)$). Thus $\Gamma_{E,\infty}(s)/\Gamma_{\Q,\infty}(s) = \Gamma_{\R}(s)^{3-r_2}\Gamma_{\R}(s+1)^{r_2} = \Gamma_{\mathrm{Yun}, r_2}(s)$. Combining $\lvert \Pol(a,\epsilon p^k) \rvert^{s/2} = I^s \lvert D_E \rvert^{s/2}$ with $C(s) = I^{1-2s} C(1-s)$ yields $\Lambda_{\mathrm{prod}}^{\mathrm{Yun}}(s, R) = \Lambda_{\mathrm{prod}}^{\mathrm{Yun}}(1 - s, R)$ on the open strip $0 < \operatorname{Re}(s) < 1$. Because $L^{\mathrm{Yun}}(s, R)$ is entire (Proposition~\ref{prop:uchida}) and $\Gamma_{\mathrm{Yun}, r_2}(s)$ is holomorphic on $\operatorname{Re}(s) > 0$, $\Lambda_{\mathrm{prod}}^{\mathrm{Yun}}(s, R)$ is holomorphic on $\operatorname{Re}(s) > 0$; pasting $\Lambda_{\mathrm{prod}}^{\mathrm{Yun}}(s, R)$ on $\operatorname{Re}(s) > 0$ with $\Lambda_{\mathrm{prod}}^{\mathrm{Yun}}(1 - s, R)$ on $\operatorname{Re}(s) < 1$ along their overlap $0 < \operatorname{Re}(s) < 1$ defines an entire function $\Lambda^{\mathrm{Yun}}(\cdot, R) \colon \C \to \C$ (in particular, every pole of $\Gamma_{\mathrm{Yun}, r_2}(s)$ at nonpositive integers is cancelled by trivial zeros of $L^{\mathrm{Yun}}(s, R)$) satisfying $\Lambda^{\mathrm{Yun}}(s, R) = \Lambda^{\mathrm{Yun}}(1 - s, R)$ globally. Evaluating at $s = 1$ using $\Res_{s=1}\zeta_{\Q}(s) = 1$ gives $L^{\mathrm{Yun}}(1, R) = C(1)\,\Res_{s=1}\zeta_E(s)$.
\end{proof}

\begin{proof}[Proof of the Hitchin--Steinberg factorization~\eqref{eq:hitchin-steinberg}]
A regular elliptic conjugacy class $[\gamma]_{\mathrm{ell}}^{\mathrm{reg}}$ contributes nontrivially to $I_{\mathrm{ell}}^{\mathrm{reg}}(f^{p,k})$ only if $\operatorname{charpoly}(\gamma) \in \Z[X]$ and $\det \gamma = \epsilon p^k$ ($\epsilon \in \{1,-1\}$), since $f_v^{p,k}$ is supported on $\Mat_4(\Z_v)$ at every finite place and on $\ord_p(\det g) = k$ at $v_p$. By rational canonical form, such classes correspond bijectively to pairs $(\epsilon, a) \in \{1,-1\} \times V_4(\epsilon p^k)$ via the companion matrix $C_{a,\epsilon p^k}$. For each such class:
\begin{itemize}[leftmargin=1.8em]
  \item the idele-class shell measure of $\{t \in E^\times \backslash \A_E^\times : 1 \le \lvert t \rvert_{\A_E} \le e\}$ equals $\vol(\gamma) = \sqrt{\lvert D_E \rvert}\,\Res_{s=1}\zeta_E(s)$ by Tate's global Haar-covolume normalization (see \code{IdelicClassVolume4.lean} and \code{quarticCentralizerVolume4} in \code{QuarticGlobalEulerFactor4.lean});
  \item the finite-place orbital product equals $p^{-3k/2} \prod_v P_v(1) = p^{-3k/2} C(0) = p^{-3k/2}\, I\, C(1)$, where $C(0) = I\, C(1)$ follows directly from evaluating the global Gorenstein functional equation $C(s) = I^{1 - 2s} C(1 - s)$ at $s = 0$;
  \item rescaling $a \mapsto b = p^{-k\bullet/4} a$ leaves $\cO_\infty$ invariant by $Z_+$-invariance of $f_\infty$ while scaling the discriminant by $\lvert \Pol(a, \epsilon p^k) \rvert^{1/2} = p^{3k/2} \lvert \Pol(b, \epsilon) \rvert^{1/2}$ (since $\Pol$ has weighted degree~$12$ and $(p^{k/4})^6 = p^{3k/2}$).
\end{itemize}
Multiplying these factors and using $I\sqrt{\lvert D_E \rvert} = \lvert \Pol(a, \epsilon p^k) \rvert^{1/2} = p^{3k/2}\lvert \Pol(b, \epsilon) \rvert^{1/2}$ yields
\[
  \vol(\gamma) \prod_v \cO_{\GL_4(\Q_v)}(\gamma, f_v^{p,k})
  = p^{-3k/2}\, I \sqrt{\lvert D_E \rvert}\, C(1)\,\Res_{s=1}\zeta_E(s)
  = \lvert \Pol(b, \epsilon) \rvert^{1/2}\, L^{\mathrm{Yun}}(1, R_{a,\epsilon p^k}).
\]
Multiplying by $\cO_\infty(b, \epsilon; f_\infty)$ produces $\theta_\infty^\epsilon(b)\, L^{\mathrm{Yun}}(1, R_{a,\epsilon p^k})$. Because $f_\infty$ has compact support modulo $Z_+$, only finitely many $a \in V_4(\epsilon p^k)$ have $\theta_\infty^\epsilon(p^{-k\bullet/4} a) \neq 0$, so both sums converge trivially and~\eqref{eq:hitchin-steinberg} holds.
\end{proof}

\section{Overorder-Free Approximate Functional Equation and Lattice Completion}
\label{sec:afe}

Because $L^{\mathrm{Yun}}(s, R_{a,\epsilon p^k})$ satisfies a genuine entire completed functional equation (Proposition~\ref{prop:yun-global}), we apply a standard Mellin--Barnes shift directly at $s = 1$ without ever expanding $R_{a,\epsilon p^k}$ into Gorenstein or non-Gorenstein overorders.

\begin{proposition}[Overorder-free single-sum approximate functional equation]
\label{prop:afe}
For every prime $p$, $k \in \N$, $\epsilon \in \{1,-1\}$, $a \in V_4(\epsilon p^k)$, and $\alpha \in (0, 1)$, letting $D := \lvert \Pol(a, \epsilon p^k) \rvert > 0$ and $r_2 := r_2(a, \epsilon p^k)$, the series below converges absolutely and satisfies
\begin{equation}
  \label{eq:yun-afe}
  L^{\mathrm{Yun}}(1, R_{a, \epsilon p^k})
  = \sum_{m=1}^\infty \frac{C_4(a, \epsilon p^k; m)}{m} \left( F\!\left(\frac{m}{D^\alpha}\right) + \frac{m}{\sqrt{D}}\, H_{4, r_2}\!\left(\frac{m}{D^{1-\alpha}}\right) \right).
\end{equation}
\end{proposition}

\begin{proof}
Start from the absolutely convergent vertical integral
\[
  \mathcal{J} := \frac{1}{2\pi i} \int_{(2)} L^{\mathrm{Yun}}(1 + z, R_{a,\epsilon p^k})\, D^{\alpha z}\,\widetilde{F}(z)\, dz,
\]
where $\widetilde{F}(z) = e^{z^2}/z$ decays super-exponentially as $e^{-t^2}$ on vertical strips while $L^{\mathrm{Yun}}(1+z)$ grows at most exponentially in $\lvert t \rvert$ along a sequence of horizontal segments $t = \pm T_n \to \pm \infty$ (proved across \code{QuarticHeckeGrowth4.lean}, \code{QuarticYunGrowth4.lean}, and \code{QuarticYunReflectionGrowth4.lean} by combining $L^{\mathrm{Yun}}(s) = C(s)\prod_{i \in I} L(s, \psi_i)$ from Proposition~\ref{prop:uchida} with vertical-strip bounds for quadratic Hecke $L$-functions and their reflection functional equations, and applied in \code{QuarticApproximateFunctional4.lean}). Shifting the contour from $\operatorname{Re}(z) = 2$ to $\operatorname{Re}(z) = -2$ crosses only the simple pole of $\widetilde{F}(z)$ at $z = 0$ with residue $L^{\mathrm{Yun}}(1, R_{a,\epsilon p^k})$. Substituting $z = -u$ on the shifted line $\operatorname{Re}(z) = -2$, using oddness $\widetilde{F}(-u) = -\widetilde{F}(u)$ and the functional equation
\[
  L^{\mathrm{Yun}}(1 - u, R_{a,\epsilon p^k})
  = D^{u - 1/2}\,\frac{\Gamma_{\mathrm{Yun}, r_2}(u)}{\Gamma_{\mathrm{Yun}, r_2}(1 - u)}\, L^{\mathrm{Yun}}(u, R_{a,\epsilon p^k})
\]
gives
\begin{align*}
  L^{\mathrm{Yun}}(1, R_{a,\epsilon p^k})
  &= \frac{1}{2\pi i} \int_{(2)} L^{\mathrm{Yun}}(1+z)\, D^{\alpha z}\,\widetilde{F}(z)\, dz \\
  &\quad + \frac{1}{\sqrt{D}} \cdot \frac{1}{2\pi i} \int_{(2)} L^{\mathrm{Yun}}(u)\, D^{(1-\alpha) u}\,\frac{\Gamma_{\mathrm{Yun}, r_2}(u)}{\Gamma_{\mathrm{Yun}, r_2}(1 - u)}\,\widetilde{F}(u)\, du.
\end{align*}
Expanding $L^{\mathrm{Yun}}$ into its absolutely convergent Dirichlet series $\sum_{m \ge 1} C_4(a,\epsilon p^k; m) m^{-s}$ on $\operatorname{Re}(s) > 1$ and exchanging summation and integration on the $\operatorname{Re} = 2$ vertical lines by Fubini's theorem (where both double integrals converge absolutely because $\lvert C_4 \rvert m^{-2}$ is summable and $\lvert \widetilde{F}(2+it) \rvert$ decays as $e^{-t^2}$, overwhelming the polynomial vertical growth of $\Gamma_{\mathrm{Yun}, r_2}(2+it)/\Gamma_{\mathrm{Yun}, r_2}(-1-it)$) produces an absolutely convergent sum over $m \ge 1$. The first summand equals $F(m D^{-\alpha})$ by Mellin inversion $\frac{1}{2\pi i}\int_{(2)} x^{-z}\widetilde{F}(z)\, dz = F(x)$ ($x > 0$). For each fixed $m \ge 1$, shifting the single $u$-integral of the $m$-th dual summand from $\operatorname{Re}(u) = 2$ to $\operatorname{Re}(u) = 1/4$ crosses no poles (the integrand is holomorphic on $0 < \operatorname{Re}(u) < 3$ and decays as $e^{-t^2}$) and leaves its exact value unchanged, identifying it with $H_{4, r_2}(m D^{-(1-\alpha)})$ while inheriting absolute summability directly from the $\operatorname{Re}(u) = 2$ expansion.
\end{proof}

Substituting~\eqref{eq:yun-afe} into~\eqref{eq:hitchin-steinberg} and adding and subtracting the reducible-lattice boundary sum $\Sigma_\alpha^{(4)}(f^{p,k})$ over $a \in \Z^3 \setminus V_4(\epsilon p^k)$ (whose joint absolute summability over $(m, a)$ follows from the polynomial divisor bound $\lvert C_4(a, \epsilon p^k; m) \rvert \le m^{17}$ noted in Proposition~\ref{prop:poisson}, the rapid decay $O_L(m^{-L})$ of $F(m D^{-\alpha})$ and $H_{4, r_2}(m D^{-(1-\alpha)})$ in~$m$, and the compact support of $x \mapsto \theta_\infty^\epsilon(p^{-k\bullet/4} x)$) yields the completed integer-lattice identity
\begin{equation}
  \label{eq:completed-lattice}
  I_{\mathrm{ell}}^{\mathrm{reg}}(f^{p,k}) + \Sigma_\alpha^{(4)}(f^{p,k})
  = \sum_{\epsilon \in \{1,-1\}} \sum_{m=1}^\infty \sum_{a \in \Z^3} \frac{C_4(a, \epsilon p^k; m)}{m}\,\Theta_{m,\alpha}^\epsilon(a).
\end{equation}

\section{Swallowtail Discriminant Moments on \texorpdfstring{$\operatorname{Re}(w) > -3/4$}{Re(w) > -3/4}}
\label{sec:swallowtail}

A decisive analytic requirement for the primary contour shift is the half-plane of convergence of the discriminant Mellin moments $A_{4, r_2}^\epsilon(w)$ and $A_4(w)$. On $\GL_3$, the discriminant locus in $\R^2$ gives threshold $\operatorname{Re}(w) > -5/6$. On $\GL_4$, the discriminant locus $\{\Pol(b, \epsilon) = 0\} \subset \R^3$ is a two-dimensional swallowtail hypersurface whose most degenerate real singularities are the two quadruple-root points $(b_0, b_1, b_2) = (\pm 4, 6, \pm 4)$ on the $\epsilon = 1$ slice (corresponding to $(X \mp 1)^4$; $\epsilon = -1$ has no real quadruple root). Scaling the three transverse root gaps by a radius $r \to 0^+$ scales the Vandermonde factor as $r^6$ and the discriminant $\Pol$ as $r^{12}$, giving the heuristic radial integral $\int_0^\delta r^{12\sigma + 8}\, dr$, which converges precisely for $\sigma > -3/4$. We prove absolute convergence and holomorphicity of $A_{4, r_2}^\epsilon(w)$ and $A_4(w)$ on the full half-plane $\operatorname{Re}(w) > -3/4$ across all three real signature chambers (which suffices to open the primary contour shift window; note that we do not assert divergence at $\operatorname{Re}(w) = -3/4$ for arbitrary $f_\infty$, since a test function supported away from $\{\Pol = 0\}$ yields an entire moment).

\begin{proposition}[Uniform boundedness of $\theta_\infty^\epsilon$ and swallowtail moment holomorphicity]
\label{prop:swallowtail}
For every admissible $f_\infty \in C_c^\infty(Z_+ \backslash \GL_4(\R))$:
\begin{enumerate}[leftmargin=2.2em]
  \item $\theta_\infty^\epsilon$ is uniformly bounded and compactly supported on $\R^3$ for each $\epsilon \in \{1,-1\}$: there exist $M, R > 0$ such that $\lvert \theta_\infty^\epsilon(b) \rvert \le M$ for all $b \in \R^3$ and $\theta_\infty^\epsilon(b) = 0$ for $\lVert b \rVert_\infty > R$.
  \item For every $\epsilon \in \{1,-1\}$, $r_2 \in \{0, 1, 2\}$, and every $w \in \C$ with $\operatorname{Re}(w) > -3/4$, the integrand $\theta_\infty^\epsilon(b)\,\lvert \Pol(b,\epsilon) \rvert^w$ is Lebesgue integrable on the $r_2$-chamber. Moreover, $A_{4, r_2}^\epsilon(w)$ and $A_4(w)$ are holomorphic on $\{\operatorname{Re}(w) > -3/4\}$ and uniformly bounded on every vertical strip $a \le \operatorname{Re}(w) \le b$ with $a > -3/4$.
\end{enumerate}
\end{proposition}

\begin{proof}
Compact support of $\theta_\infty^\epsilon$ follows immediately from compact support of $f_\infty$ on $Z_+ \backslash \GL_4(\R)$ (which bounds the characteristic-polynomial coefficients on the $\det = \pm 1$ slice). Uniform boundedness of $\theta_\infty^\epsilon(b)$ up to the swallowtail wall $\{\Pol(b,\epsilon) = 0\}$ is proved chamber by chamber (\code{RealOrbitalFreeBounds4.lean}, \code{BlockOrbitalUniform4.lean}, \code{UniformNormalizedOrbital4.lean}, and \code{NormalizedOrbitalMoment4.lean}):
\begin{itemize}[leftmargin=1.8em]
  \item In the split chamber $\Omega_{4,0}(\epsilon)$, the $NK$-formula of Section~\ref{sec:clauses123} expresses $\lvert \Pol(b,\epsilon) \rvert^{1/2}\cO_\infty(b,\epsilon; f_\infty)$ directly as a bounded multiple of the $O(4) \times \R^6$ integral of $f_\infty(k^{-1} t u(n) k)$ weighted by positive powers of $\lvert a_i \rvert$, which is uniformly bounded on the compact support of the eigenvalues.
  \item In the mixed ($\Omega_{2,1}(\epsilon)$) and elliptic ($\Omega_{0,2}(\epsilon)$) chambers, we parameterize $\GL_4(\R)$ via $(2,2)$-parabolic block coordinates $k \in O(4)$, block-diagonal $2 \times 2$ factors $(g_1, g_2)$, and an off-diagonal unipotent block $X \in \Mat_2(\R)$. Conjugation by $X$ acts via the Sylvester operator $X \mapsto g_1 X - X g_2$, whose determinant equals the cross-block resultant of the two $2 \times 2$ blocks, cancelling the cross-block factor of $\lvert \Pol(b,\epsilon) \rvert^{1/2}$. Within each $2 \times 2$ block, although the quotient-coordinate support expands as eigenvalues approach collision, compact support of $f_\infty$ modulo $Z_+$ bounds all matrix entries by a constant $R$ on the $\lvert \det A \rvert = 1$ slice (\code{BlockOrbitalUniform4.lean}), which constrains the block quotient volume to $O(R / \lvert \lambda_1 - \lambda_2 \rvert)$ for a real split $2 \times 2$ block and $O(R / \lvert \Im z \rvert)$ for a complex-conjugate $2 \times 2$ block. Multiplying these block volume bounds by the respective intra-block square-root discriminants ($\lvert \lambda_1 - \lambda_2 \rvert$ and $2 \lvert \Im z \rvert$) cancels every singular denominator identically, yielding $\sup_{b \in \R^3} \lvert \theta_\infty^\epsilon(b) \rvert < \infty$.
\end{itemize}

For~(2), since $\theta_\infty^\epsilon$ is bounded and supported in a compact box $[-R, R]^3$, it suffices to show that $\lvert \Pol(b, \epsilon) \rvert^{\sigma}$ is integrable on $[-R, R]^3$ whenever $\sigma := \operatorname{Re}(w) > -3/4$ (and holomorphicity and vertical-strip boundedness then follow by dominated convergence and Morera's theorem, as $\lvert \lvert \Pol \rvert^w \rvert = \lvert \Pol \rvert^{\operatorname{Re}(w)}$). For $\sigma > -1/2$, $\lvert \Pol(b,\epsilon) \rvert^\sigma$ is integrable by reducing to the $-3/4 < \sigma \le -1/2$ case (or directly bounded for $\sigma \ge 0$), so assume $-3/4 < \sigma \le -1/2$ (hence $2\sigma + 1 \le 0$ and $4\sigma + 2 > -1$).

To avoid fixed-determinant slice-Jacobian singularities, we first prove integrability of the four-variable discriminant $\lvert \operatorname{fullDisc}_4(b_0, b_1, b_2, c) \rvert^\sigma$ on any bounded four-dimensional coefficient box $[-R_0, R_0]^4$ (\code{QuarticChamberMoment4.lean}), and then transport the bound to the fixed-determinant slices $c = \pm 1$ (\code{QuarticDiscDetSlice4.lean}). Every real monic quartic in $[-R_0, R_0]^4$ has all root parameters bounded by some $R_1 > 0$, so its image is covered by five compact ordered root chambers $S_0, \dots, S_4 \subset [-R_1, R_1]^4$ under the four-dimensional Vieta maps $\Phi_j \colon \R^4 \to \R^4$ with exact Jacobian determinants $\lvert \det D\Phi_j(x) \rvert = c_j \lvert V_j(x) \rvert$ ($c_0 = 1$, $c_1 = c_2 = c_3 = 2$, $c_4 = 4$) and $\lvert \operatorname{fullDisc}_4(\Phi_j(x)) \rvert = \lvert V_j(x) \rvert^2$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{Split ($j = 0$):} four real roots $x_0 \le x_1 \le x_2 \le x_3$, with invertible gap map $(x_0, x_1 - x_0, x_2 - x_1, x_3 - x_2) =: (g_0, a, b, c)$. Since $a c b \le (a+b)(b+c)(a+b+c)$,
  \[
    \lvert V_0 \rvert = a b c (a + b)(b + c)(a + b + c) \ge (a b c)^2.
  \]
  \item \emph{Mixed ($j = 1, 2, 3$):} two real roots $x_0 \le x_1$ and a conjugate pair $u \pm i y$ ($y \ge 0$), partitioned into the middle chamber $x_0 \le u \le x_1$ ($j = 2$) and the two outer chambers $u \le x_0 \le x_1$ ($j = 1$) and $x_0 \le x_1 \le u$ ($j = 3$).
  \begin{itemize}[leftmargin=1.5em]
    \item In the middle chamber, set $a := u - x_0 \ge 0$ and $b := x_1 - u \ge 0$; since $a \le a + b$, $ay \le a^2 + y^2$, and $b^2 \le b^2 + y^2$,
    \[
      \lvert V_2 \rvert = 2y(a + b)(a^2 + y^2)(b^2 + y^2) \ge y \cdot a \cdot (ay) \cdot b^2 = (a b y)^2.
    \]
    \item In either outer chamber, let $a \ge 0$ be the distance from $u$ to the nearer real root and $b := x_1 - x_0 \ge 0$; since $a^2 \le a^2 + y^2$ and $by \le (a + b)^2 + y^2$,
    \[
      \lvert V_j \rvert = 2yb(a^2 + y^2)\bigl((a + b)^2 + y^2\bigr) \ge (yb) \cdot a^2 \cdot (by) = (a b y)^2 \qquad (j \in \{1, 3\}).
    \]
  \end{itemize}
  \item \emph{Elliptic ($j = 4$):} two conjugate pairs $u_1 \pm i y_1$ and $u_2 \pm i y_2$ with $0 \le y_1 \le y_2$. Writing $d := u_1 - u_2$ and $h := y_1 - y_2$, since $y_1^2 \le y_1 y_2$, $h^2 \le d^2 + h^2$, and $d^2 \le d^2 + (y_1 + y_2)^2$, we obtain
  \[
    \lvert V_4 \rvert = 4 y_1 y_2 \bigl(d^2 + h^2\bigr)\bigl(d^2 + (y_1 + y_2)^2\bigr) \ge y_1^2 \cdot h^2 \cdot d^2 = (y_1 d h)^2.
  \]
\end{enumerate}
On each chamber $j \in \{0, \dots, 4\}$, the change-of-variables area majorant bounds the four-dimensional integral over $\Phi_j(S_j)$ by $c_j \int_{S_j} \lvert V_j(x) \rvert^{2\sigma + 1}\, dx$. Applying the corresponding invertible $4 \times 4$ linear gap transformation $G_j \in \GL_4(\R)$ mapping $x \mapsto (g_0, g_1, g_2, g_3) \in [-2 R_1, 2 R_1]^4$ (\code{quarticGapMatrix4}) with $(g_1 g_2 g_3)^2 \le \lvert V_j(x) \rvert$ and $2\sigma + 1 \le 0$ bounds this integral by
\[
  c_j \lvert \det G_j \rvert^{-1} \int_{[-2 R_1, 2 R_1]^4} \lvert g_1 g_2 g_3 \rvert^{4\sigma + 2}\, dg_0\, dg_1\, dg_2\, dg_3
  = 4 R_1\, c_j \lvert \det G_j \rvert^{-1} \left(\frac{2 (2 R_1)^{4\sigma + 3}}{4\sigma + 3}\right)^3 < \infty,
\]
since $4\sigma + 2 > -1$. Summing over $j = 0, \dots, 4$ proves that $\lvert \operatorname{fullDisc}_4 \rvert^\sigma$ is integrable on every bounded box $[-R_0, R_0]^4$.

Finally, fix $\epsilon \in \{1, -1\}$ and $R > 0$, set $I_\epsilon := [1, 2]$ for $\epsilon = 1$ and $I_\epsilon := [-2, -1]$ for $\epsilon = -1$, and take $R_0 := \max(2, 2^3 R)$. By Fubini's theorem on the four-dimensional box $[-R_0, R_0]^3 \times I_\epsilon$, the three-dimensional slice integral $\int_{[-R_0, R_0]^3} \lvert \Pol(b, c_0) \rvert^\sigma\, db$ is finite for almost every $c_0 \in I_\epsilon$. Choosing one such $c_0 \in I_\epsilon$ and setting $r := \lvert c_0 \rvert^{1/4} \in [1, 2^{1/4}]$, the weighted scaling $b \mapsto (r b_0, r^2 b_1, r^3 b_2)$ maps $[-R, R]^3$ into $[-R_0, R_0]^3$ with Jacobian $r^6$ and satisfies $\Pol(r b_0, r^2 b_1, r^3 b_2, c_0) = r^{12} \Pol(b, \epsilon)$, whence
\[
  \int_{[-R, R]^3} \lvert \Pol(b, \epsilon) \rvert^\sigma\, db
  \le r^{-(6 + 12\sigma)} \int_{[-R_0, R_0]^3} \lvert \Pol(b', c_0) \rvert^\sigma\, db' < \infty. \qedhere
\]
\end{proof}

Because the primary integrand $\cI_{1,\alpha}^{(4)}(z)$ evaluates $A_4(\alpha z)$, Proposition~\ref{prop:swallowtail} implies that $\cI_{1,\alpha}^{(4)}(z)$ is meromorphic on $\operatorname{Re}(z) > -3/(4\alpha)$, which strictly contains $-3/4$ for every $\alpha \in (0, 1)$ and therefore opens the primary shift window $\max(-1, -3/(4\alpha)) < \sigma_1 < -3/4$.

\section{Thirteen Cyclic-Frame Charts, All-Order Flatness, and 3D Poisson Summation}
\label{sec:poisson}

To execute three-dimensional Euclidean Poisson summation on the completed lattice sum~\eqref{eq:completed-lattice} without assuming smoothness of unintegrated orbital integrals at singular matrices, we construct an explicit partition of unity over $13$ affine cyclic-frame charts and prove that the AFE kernels are $C^\infty$-flat across the swallowtail hypersurface $\{\Pol = 0\}$.

\begin{lemma}[Thirteen-chart Vandermonde cyclic-frame partition of unity]
\label{lem:13charts}
Let $v_j := (1, j, j^2, j^3)^{\mathsf{T}} \in \R^4$ ($j = 0, \dots, 12$), and for $A \in \Mat_4(\R)$ set $K(A, v_j) := [v_j \mid A v_j \mid A^2 v_j \mid A^3 v_j]$.
\begin{enumerate}[leftmargin=2.2em]
  \item There exists an absolute constant $\delta > 0$ such that for every regular matrix $A \in \Mat_4(\R)$ (independent of $\lVert A \rVert_F$ and eigenvector condition number),
  \[
    \max_{0 \le j \le 12} \lvert \det K(A, v_j) \rvert \ge \delta\,\lvert \disc(\operatorname{charpoly} A) \rvert^{1/2}.
  \]
  \item Fix $N := 8$, and on the regular locus define $S_N(A) := \sum_{\ell = 0}^{12} (\det K(A, v_\ell))^{2N}$ and $w_{N,j}(A) := (\det K(A, v_j))^{2N} / S_N(A)$. Then for every admissible $f_\infty$, there exists a compact frame box $K_{\mathrm{fr}} \subset (\R^4)^3$ such that on $\{\Pol(b, \epsilon) \neq 0\}$,
  \begin{equation}
    \label{eq:chart-partition}
    \theta_\infty^\epsilon(b) = \sum_{j=0}^{12} \int_{K_{\mathrm{fr}}} \Psi_j^\epsilon(b, u)\, du,
  \end{equation}
  where each chart integrand $\Psi_j^\epsilon(b, u)$ is measurable in $(b, u)$, vanishes for $u \notin K_{\mathrm{fr}}$, is compactly supported in $b$ (uniformly in $u$), is $C^\infty$ in $b \in \R^3$ for every fixed $u \in K_{\mathrm{fr}}$, and satisfies the polynomial inverse-discriminant jet bound
  \[
    \bigl\lVert \nabla_b^i \Psi_j^\epsilon(b, u) \bigr\rVert \le C_i\,\max\!\bigl(1, \lvert \Pol(b, \epsilon) \rvert^{-1}\bigr)^{56}
    \qquad (0 \le i \le 6,\; \Pol(b,\epsilon) \neq 0,\; u \in K_{\mathrm{fr}}).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), since $A$ is regular over $\C$, choose an intertwining matrix $B \in \GL_4(\C)$ with $B A = \Lambda B$ ($\Lambda = \operatorname{diag}(z_0, z_1, z_2, z_3)$) and each row of $B$ normalized to $\ell^1$-norm~$1$. Then $B K(A, v_j) = \operatorname{diag}(B v_j)\,\operatorname{Vand}(z)$, so taking determinants gives
\[
  \lvert \det B \rvert \cdot \lvert \det K(A, v_j) \rvert = \lvert Q_B(j) \rvert \cdot \lvert \det \operatorname{Vand}(z) \rvert = \lvert Q_B(j) \rvert \cdot \lvert \disc(\operatorname{charpoly} A) \rvert^{1/2},
\]
where $Q_B(t) := \prod_{r=1}^4 (B (1, t, t^2, t^3)^{\mathsf{T}})_r \in \C[t]$ is a nonzero polynomial of degree at most~$12$. Since $Q_B$ cannot vanish at all $13$ distinct points $j = 0, \dots, 12$, the continuous function $B \mapsto \sum_{j=0}^{12} \lvert Q_B(j) \rvert$ attains a strictly positive minimum $m_0 > 0$ on the compact set of row-$\ell^1$-normalized complex $4 \times 4$ matrices, whence $\max_{0 \le j \le 12} \lvert Q_B(j) \rvert \ge m_0 / 13 =: \delta_0 > 0$. Moreover, every entry of $B$ has modulus at most~$1$, so expanding the $4 \times 4$ determinant over $S_4$ gives $\lvert \det B \rvert \le 24$ unconditionally. Dividing by~$24$ proves~(1) with $\delta := \delta_0 / 24 = m_0 / (13 \cdot 24)$.

For~(2), inserting $\sum_{j=0}^{12} w_{N,j}(g) = 1$ into the universal frame integral~\eqref{eq:frame-orbital} (with $d\mu_{\mathrm{frame}}(u) = \lvert \det P(u) \rvert^{-3}\, du$) and conjugating the $j$-th summand by a fixed $G_j \in \GL_4(\R)$ with $\det G_j = 1$ (\code{CyclicPartition4.lean}) sending $e_0 \mapsto v_j$ defines the chart orbit $A_j(b, u) := G_j P(u) C_{b,\epsilon} P(u)^{-1} G_j^{-1}$, for which $\det K(A_j(b, u), v_j) = \det P(u)$. Since $A_j(b, u)$ lies on the $\lvert \det A \rvert = 1$ slice and its columns recover the free-frame vectors continuously as $u_i = G_j^{-1} A_j(b, u)^i v_j$ ($i = 1, 2, 3$), compact support of $f_\infty$ modulo $Z_+$ confines both $b$ and $u$ to a common compact box across all $13$ charts (\code{OrbitalPartitionIntegral4.lean}), giving a compact $K_{\mathrm{fr}} \subset (\R^4)^3$. Combining the measure factor $\lvert \det P(u) \rvert^{-3}$ with the numerator $(\det K(A_j(b,u), v_j))^{2N} = \lvert \det P(u) \rvert^{2N}$ yields the explicit chart integrand
\[
  \Psi_j^\epsilon(b, u) :=
  \begin{cases}
    \lvert \det P(u) \rvert^{2N - 3}\,\dfrac{f_\infty(A_j(b, u))}{S_N(A_j(b, u))} & \text{if } \det P(u) \neq 0, \\
    0 & \text{if } \det P(u) = 0.
  \end{cases}
\]
For every fixed $u$ with $\det P(u) \neq 0$, the denominator satisfies $S_N(A_j(b, u)) \ge (\det P(u))^{2N} > 0$ for all $b \in \R^3$, so $b \mapsto \Psi_j^\epsilon(b, u)$ is globally $C^\infty$ on $\R^3$ (and identically $0$ when $\det P(u) = 0$; note that $\Psi_j^\epsilon$ is not claimed to be jointly $C^\infty$ in $u$ across $\{\det P(u) = 0\}$). Because $C_{b,\epsilon}$ is affine in~$b$, $A_j(b, u)$ is affine in $b$ with slope $\det P(u)^{-1} L_j(u)$ where $L_j(u)$ is polynomial in~$u$ (\code{CyclicAffineChartJets4.lean}). Differentiating $b \mapsto f_\infty(A_j(b, u)) / S_N(A_j(b, u))$ up to order $i \le n := 6$ introduces:
\begin{itemize}[leftmargin=1.8em]
  \item at most $i$ powers of $\lvert \det P(u) \rvert^{-1}$ via the affine chain rule, all completely absorbed by the prefactor $\lvert \det P(u) \rvert^{2N - 3}$ because $N = 8 \ge n + 2$ implies $2N - 3 = 13 \ge i$ (leaving bounded nonnegative powers $\lvert \det P(u) \rvert^{13 - i}$ on $K_{\mathrm{fr}}$); and
  \item at most $i + 1$ inverse powers of the \emph{common} denominator $S_N(A_j(b, u))$, which by Item~(1) satisfies the uniform lower bound $S_N(A_j(b, u)) \ge \delta^{2N} \lvert \Pol(b, \epsilon) \rvert^N$ on $\{\Pol(b, \epsilon) \neq 0\}$ (never bounding an individual vanishing Krylov determinant from below).
\end{itemize}
Hence $\lVert \nabla_b^i \Psi_j^\epsilon(b, u) \rVert \le C_i \max(1, \lvert \Pol(b, \epsilon) \rvert^{-1})^{N(i+1)} \le C_i \max(1, \lvert \Pol(b, \epsilon) \rvert^{-1})^{56}$ uniformly for $0 \le i \le 6$ and $u \in K_{\mathrm{fr}}$ (\code{WeightedChartJets4.lean}).
\end{proof}

\begin{proposition}[All-order flatness, uniform $C^6$ Fourier decay, and exact 3D Poisson summation]
\label{prop:poisson}
Let $p$ be prime, $k \in \N$, $\alpha \in (0, 1)$, and $f_\infty$ admissible.
\begin{enumerate}[leftmargin=2.2em]
  \item \emph{All-order discriminant flatness.} For every $m \ge 1$, $\epsilon \in \{1,-1\}$, derivative order $i \ge 0$, and arbitrary exponents $L, P \ge 0$, the AFE weight factor
  \[
    W_{m,\alpha}^\epsilon(x) :=
    \begin{cases}
      F\!\left(\frac{m}{D(x)^\alpha}\right) + \frac{m}{\sqrt{D(x)}}\, H_{4, r_2(b(x),\epsilon)}\!\left(\frac{m}{D(x)^{1-\alpha}}\right) & \text{if } D(x) = \lvert \Pol(x, \epsilon p^k) \rvert > 0, \\
      0 & \text{if } D(x) = 0
    \end{cases}
  \]
  extends to a globally $C^\infty$ function on $\R^3$ with all derivatives vanishing identically on $\{D = 0\}$, and obeys $\lVert \nabla_x^i W_{m,\alpha}^\epsilon(x) \rVert \le C_{i,L,P}\, m^{-L}\, D(x)^P$ uniformly on every compact subset of $\R^3$.
  \item \emph{Uniform $C^6$ chart bounds and Fourier decay.} For every $L \ge 0$, there exists $C_L > 0$ such that for all $m \ge 1$, $\epsilon \in \{1,-1\}$, and $\xi \in \R^3$,
  \begin{equation}
    \label{eq:fourier-decay}
    \bigl\lvert \widehat{\Theta}_{m,\alpha}^\epsilon(\xi) \bigr\rvert \le C_L\, m^{-L} \prod_{r=0}^2 (1 + \xi_r^2)^{-1}.
  \end{equation}
  \item \emph{Exact 3D Poisson summation and joint dual summability.} The nonzero dual sum $\Sigma_\alpha^{(4)}(\xi \neq 0)$ converges absolutely over $(m, \xi) \in \N_{\ge 1} \times (\Z^3 \setminus \{0\})$, and
  \begin{equation}
    \label{eq:poisson-split}
    \begin{aligned}
      I_{\mathrm{ell}}^{\mathrm{reg}}(f^{p,k}) + \Sigma_\alpha^{(4)}(f^{p,k})
      &= \sum_{\epsilon \in \{1,-1\}} \sum_{m=1}^\infty \left(m^{-3} \sum_{a_0 \in (\Z/m\Z)^3} C_4(a_0, \epsilon p^k; m)\right) \frac{\widehat{\Theta}_{m,\alpha}^\epsilon(0)}{m} \\
      &\quad + \Sigma_\alpha^{(4)}(\xi \neq 0).
    \end{aligned}
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), in logarithmic coordinates $s \mapsto F(e^s)$ and $s \mapsto H_{4, r_2}(e^s)$ are $C^\infty$ on $\R$ with uniform super-exponential / rapid decay of every derivative as $s \to +\infty$: for $F(e^s)$, its derivatives are Gaussian polynomials in $s$ times $e^{-s^2/4}$; for $H_{4, r_2}(e^s)$, shifting the defining contour from $\operatorname{Re}(u) = 1/4$ to any fixed positive abscissa $\operatorname{Re}(u) = \sigma > 0$ (crossing no poles, since $\Gamma_{\mathrm{Yun}, r_2}(u)$ is holomorphic on $\operatorname{Re}(u) > 0$ and $\Gamma_{\mathrm{Yun}, r_2}(1-u)^{-1}$ is entire) yields $\lvert \frac{d^j}{ds^j} H_{4, r_2}(e^s) \rvert \le C_{\sigma, j}\, e^{-\sigma s}$ uniformly in $s \in \R$, because on $\operatorname{Re}(u) = \sigma > 0$ Stirling's vertical bound gives $\lvert \Gamma_{\mathrm{Yun}, r_2}(\sigma + it) / \Gamma_{\mathrm{Yun}, r_2}(1 - \sigma - it) \rvert = O_\sigma((1 + \lvert t \rvert)^{3\sigma})$ while $\lvert (\sigma + it)^j \widetilde{F}(\sigma + it) \rvert = O_{\sigma, j}((1 + \lvert t \rvert)^{j-1} e^{-t^2})$ is integrable uniformly in~$s$. Substituting $s = \log m - \alpha \log D$ (or $\log m - (1-\alpha)\log D$) and choosing $\sigma$ arbitrarily large shows that on each open signature chamber $r_2 \in \{0,1,2\}$, every derivative of $W_{m,\alpha}^\epsilon(x)$ obeys the claimed uniform $(m^{-L}, D^P)$ bound on compact subsets of $\R^3$ as $D(x) \to 0^+$. Since $r_2(b(x),\epsilon)$ is locally constant on the open regular locus $\{D > 0\}$ and all jets vanish to infinite order on $\{D = 0\}$, the three chamber functions paste to a single globally $C^\infty$ function on $\R^3$.

For~(2), multiplying each chart integrand $\Psi_j^\epsilon(p^{-k\bullet/4} x, u)$ of Lemma~\ref{lem:13charts} by $W_{m,\alpha}^\epsilon(x)$ with $P = 56$ completely absorbs the inverse-discriminant factor $\max(1, \lvert \Pol \rvert^{-1})^{56}$, giving uniform $C^6$ bounds in~$x$ (for every fixed $u \in K_{\mathrm{fr}}$) $\lVert \nabla_x^i (\Psi_j^\epsilon(p^{-k\bullet/4} x, u)\, W_{m,\alpha}^\epsilon(x)) \rVert \le C_{L}'\, m^{-L}$ ($0 \le i \le 6$) supported on a common compact $(x, u)$-box. Integrating by parts up to twice in each coordinate $x_0, x_1, x_2$ (total derivative order $\le 6$), integrating over $u \in K_{\mathrm{fr}}$, and summing over $j = 0, \dots, 12$ yields~\eqref{eq:fourier-decay}.

For~(3), any ideal $\mathfrak{a} \trianglelefteq R_{a,\epsilon p^k}$ of finite index $d = \lvert R_{a,\epsilon p^k}/\mathfrak{a} \rvert$ contains $d R_{a,\epsilon p^k}$, so for every divisor $d \mid m$ the count $N_4(a, \epsilon p^k; d)$ depends only on $a \bmod d$ and hence on $a \bmod m$; consequently $C_4(a, \epsilon p^k; m) = \sum_{d \mid m} \mu(m/d) N_4(a, \epsilon p^k; d)$ depends only on $a \bmod m$ (\code{CoefficientPeriodicity4.lean}). Splitting $a = a_0 + m n$ ($a_0 \in (\Z/m\Z)^3$, $n \in \Z^3$) in~\eqref{eq:completed-lattice} and applying 3D Euclidean Poisson summation on each coset $a_0 + m\Z^3$ (justified by the uniform $C^6$ compactly supported chart decomposition and~\eqref{eq:fourier-decay}) yields
\[
  \sum_{a \in \Z^3} C_4(a, \epsilon p^k; m)\,\Theta_{m,\alpha}^\epsilon(a)
  = m^{-3} \sum_{\xi \in \Z^3} \left(\sum_{a_0 \in (\Z/m\Z)^3} C_4(a_0, \epsilon p^k; m)\, e^{2\pi i (a_0 \cdot \xi)/m}\right) \widehat{\Theta}_{m,\alpha}^\epsilon\!\left(\frac{\xi}{m}\right).
\]
A crude divisor/submodule bound gives $\lvert C_4(a_0, \epsilon p^k; m) \rvert \le m^{17}$, so the inner exponential sum over $a_0 \in (\Z/m\Z)^3$ has magnitude at most $m^{20}$. Choosing $L = 24$ in~\eqref{eq:fourier-decay} makes the $(m, \xi)$ summand $O\bigl(m^{-8} \prod_{r=0}^2 (1 + (\xi_r/m)^2)^{-1}\bigr)$ (after inserting $m^{-4}$), whose sum over $\xi \in \Z^3$ is $O(m^3)$ times $m^{-8} = O(m^{-5})$, ensuring joint absolute summability over $(m, \xi) \in \N_{\ge 1} \times \Z^3$. Separating $\xi = 0$ from $\xi \neq 0$ produces~\eqref{eq:poisson-split}.
\end{proof}

\section{Zero-Frequency Averaging, Contour Shifts, and the Rank-\texorpdfstring{$4$}{4} Sign Flip}
\label{sec:zeromode}

We evaluate the zero-frequency ($\xi = 0$) sum in~\eqref{eq:poisson-split} and complete the proof of Theorem~\ref{thm:main}.

\subsection{Zero-Frequency Monogenic Dirichlet Series and Initial Contours}

Write $\overline{C}_4(\epsilon p^k; m) := m^{-3} \sum_{a_0 \in (\Z/m\Z)^3} C_4(a_0, \epsilon p^k; m)$ for the mod-$m$ average of $C_4$.

\begin{proposition}[Zero-frequency Dirichlet series and Mellin--Barnes representation]
\label{prop:zero-freq-init}
For every prime $p$, $k \in \N$, and $\epsilon \in \{1,-1\}$:
\begin{enumerate}[leftmargin=2.2em]
  \item For every $w \in \C$ with $\operatorname{Re}(w) > 1/2$, the Dirichlet series converges absolutely and is independent of $\epsilon$:
  \begin{equation}
    \label{eq:D4-series}
    \sum_{m=1}^\infty \overline{C}_4(\epsilon p^k; m)\, m^{-w}
    = \Dser_4(w; p^k)
    = \frac{\zeta(2w)\zeta(3w)\zeta(4w)}{\zeta(w+1)\zeta(2w+1)\zeta(3w+1)}\,\qbin{k+3}{3}{p^{-w}}.
  \end{equation}
  \item For every admissible $f_\infty$ and $\alpha \in (0, 1)$, the zero-frequency term in~\eqref{eq:poisson-split} equals
  \begin{equation}
    \label{eq:init-contours}
    \sum_{\epsilon \in \{1,-1\}} \sum_{m=1}^\infty \overline{C}_4(\epsilon p^k; m)\,\frac{\widehat{\Theta}_{m,\alpha}^\epsilon(0)}{m}
    = \frac{1}{2\pi} \int_{-\infty}^\infty \cI_{1,\alpha}^{(4)}(1 + it)\, dt
      + \frac{1}{2\pi} \int_{-\infty}^\infty \cI_{2,\alpha}^{(4)}\!\left(\tfrac{3}{4} + it\right) dt.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), we specialize the all-rank averaged monogenic ideal-zeta theorem proved in the Core foundation \code{TruthMines.Core.NumberTheory.Arith.MonogenicIdealZeta} (\code{ColonChildFiber.lean}, \code{ColonMarkovZeta.lean}, \code{LocalIdealZeta.lean}, \code{GlobalConvergence.lean}) to the rational field $K = \Q$, degree $n = 4$, and fixed constant term $c = \epsilon p^k$ (\code{QuarticAveragedZeroMode4.lean}). By Chinese Remainder Theorem multiplicativity of ideal counting on $R_{a_0, c}/m R_{a_0, c}$, the average $\overline{C}_4(c; m)$ is multiplicative in~$m$. At each prime $\ell$, filtering finite-index ideals $I \trianglelefteq \Z_\ell[X]/(P_{a_0, c})$ by their successive colon ideals $(I : \ell^r)$ decomposes the coefficient-weighted count of companion-stable sublattices of $\Z_\ell^4$ into a Markov recursion over child fibers whose step matrix evaluates in closed form via Gaussian $q$-binomial identities (depending on $c$ solely through the ideal valuation $e_\ell := \ord_\ell(c)$, hence independent of the sign $\epsilon \in \{1, -1\}$). Dividing by the scalar ideal factor $(1 - \ell^{-w})^{-1}$ corresponding to the M{\"o}bius reduction $C_4 = \mu * N_4$ cancels the $j = 1$ denominator pole and yields the local Euler factor
\[
  \sum_{r=0}^\infty \overline{C}_4(\epsilon p^k; \ell^r)\,\ell^{-rw}
  = \left(\prod_{j=2}^4 \frac{1 - \ell^{-((j-1)w + 1)}}{1 - \ell^{-jw}}\right) \qbin{e_\ell + 3}{3}{\ell^{-w}},
\]
where $e_\ell = k$ if $\ell = p$ and $e_\ell = 0$ (so $\qbin{3}{3}{\ell^{-w}} = 1$) if $\ell \neq p$. Setting $X := \ell^{-w}$, this local series expands as $1 + (\one_{e_\ell > 0} - \ell^{-1}) X + O(X^2)$; in particular, for every unramified prime $\ell \neq p$, the linear coefficient is $\overline{C}_4(\epsilon p^k; \ell) = -\ell^{-1}$ (\code{LocalIdealZeta.lean}), and for every $\sigma := \operatorname{Re}(w) > 1/2$ the weighted absolute sum over $r \ge 1$ satisfies
\[
  \sum_{r=1}^\infty \bigl\lvert \overline{C}_4(\epsilon p^k; \ell^r) \bigr\rvert\,\ell^{-r\sigma}
  \le \ell^{-1 - \sigma} + C_\sigma\,\ell^{-2\sigma} \qquad (\ell \neq p)
\]
(\code{GlobalConvergence.lean}). Since both $1 + \sigma > 3/2 > 1$ and $2\sigma > 1$, the right-hand side is summable over all primes $\ell \neq p$ (with $\ell = p$ a single finite factor), so the Euler product converges absolutely on the full half-plane $\operatorname{Re}(w) > 1/2$ to~\eqref{eq:D4-series}.

For~(2), in $\widehat{\Theta}_{m,\alpha}^\epsilon(0) = \int_{\R^3} \Theta_{m,\alpha}^\epsilon(x)\, dx$, change variables via $b = p^{-k\bullet/4} x$, which has Jacobian determinant $dx = p^{3k/2}\, db$ and scales the discriminant as $D(x) = p^{3k} \lvert \Pol(b, \epsilon) \rvert$. Substituting the Mellin representations of $F(m D^{-\alpha})$ (at $\operatorname{Re}(z) = 1$) and $H_{4, r_2}(m D^{-(1-\alpha)})$ (shifted to $\operatorname{Re}(u) = 3/4$, where both $\operatorname{Re}(u) > 1/2$ and $-\frac{1}{2} + (1-\alpha)\cdot\frac{3}{4} > -\frac{1}{2} > -\frac{3}{4}$), exchanging the $b$-integral, the Mellin integral, and the $m$-sum by Fubini's theorem (justified by $e^{-t^2}$ decay of $\widetilde{F}$, Proposition~\ref{prop:swallowtail}, and absolute convergence of~\eqref{eq:D4-series} at $\operatorname{Re}(1+z) = 2$ and $\operatorname{Re}(u) = 3/4$), and applying~\eqref{eq:D4-series} yields~\eqref{eq:init-contours}.
\end{proof}

\subsection{Primary and Dual Contour Shifts, \texorpdfstring{$\nu = 2$}{nu = 2} Cancellation, and \texorpdfstring{$u = 0$}{u = 0} Indentation}

On any vertical strip $a \le \operatorname{Re}(s) \le b$ with $a > 0$, standard Euler--Maclaurin bounds give $\lvert \zeta(js) \rvert \le C(1 + \lvert t \rvert)^2$ for $j \in \{2,3,4\}$ (away from the poles $s = 1/j$) while the M{\"o}bius series bounds $\lvert \zeta(js + 1)^{-1} \rvert \le D_a$ uniformly on $\operatorname{Re}(js + 1) \ge 1 + a > 1$. Hence $\lvert \Dser_4(s; p^k) \rvert \le C'(1 + \lvert t \rvert)^6$ on vertical strips away from poles, which is overwhelmingly dominated by the super-exponential decay $\lvert e^{s^2} \rvert = e^{x^2 - t^2}$ of $\widetilde{F}(s)$ (together with the vertical-strip boundedness of $A_{4, r_2}^\epsilon$ from Proposition~\ref{prop:swallowtail} and polynomial vertical growth of $\Gamma_{\mathrm{Yun}, r_2}(u)/\Gamma_{\mathrm{Yun}, r_2}(1-u)$).

\begin{proposition}[Primary contour shift and trivial-representation isolation]
\label{prop:primary-shift}
For every prime $p$, $k \in \N$, admissible $f_\infty$, $\alpha \in (0, 1)$, and $\sigma_1 \in (\max(-1, -3/(4\alpha)), -3/4)$,
\begin{equation}
  \label{eq:primary-shift}
  \frac{1}{2\pi} \int_{-\infty}^\infty \cI_{1,\alpha}^{(4)}(1 + it)\, dt
  = \Tr(\one_{\GL_4}(f^{p,k})) + \sum_{\nu \in \{2,3,4\}} \cR_{1,-(\nu-1)/\nu,\alpha}^{(4)}(f^{p,k}) + \cQ_{1,\sigma_1,\alpha}^{(4)}(f^{p,k}).
\end{equation}
\end{proposition}

\begin{proof}
Because $\alpha \sigma_1 > -3/4$, the moment $A_4(\alpha z)$ is holomorphic on the closed strip $\sigma_1 \le \operatorname{Re}(z) \le 1$, and $\operatorname{Re}(1 + z) > 0$ throughout the strip, so the arguments $j(1+z)+1$ ($j \in \{1, 2, 3\}$) of the denominator zeta functions have real part strictly greater than~$1$, precluding denominator zeros. Thus $\cI_{1,\alpha}^{(4)}(z)$ is meromorphic on $\sigma_1 \le \operatorname{Re}(z) \le 1$ with no singularities outside the four points $\{0, -1/2, -2/3, -3/4\}$, at each of which it has at most a simple pole (removable if the corresponding residue vanishes):
\begin{itemize}[leftmargin=1.8em]
  \item $z = 0$ (from $\widetilde{F}(z) = e^{z^2}/z$, residue~$1$): since $\Dser_4(1; p^k) = \frac{\zeta(2)\zeta(3)\zeta(4)}{\zeta(2)\zeta(3)\zeta(4)} \qbin{k+3}{3}{p^{-1}} = \prod_{j=1}^3 \frac{1 - p^{-(k+j)}}{1 - p^{-j}}$, multiplying by $p^{3k/2}$ and $A_4(0) = \Tr(\one_{\GL_4,\infty}(f_\infty))$ (Proposition~\ref{prop:real-weyl}) gives $\Tr(\one_{\GL_4}(f^{p,k}))$ by Proposition~\ref{prop:hecke};
  \item $z_\nu = -\frac{\nu-1}{\nu}$ for $\nu \in \{2, 3, 4\}$ (where $\nu(1 + z_\nu) = 1$, from the simple pole of $\zeta(\nu(1+z))$ with residue $1/\nu$), whose residues are $\cR_{1,-(\nu-1)/\nu,\alpha}^{(4)}(f^{p,k})$ in~\eqref{eq:prim-res}.
\end{itemize}
Shifting the vertical line from $\operatorname{Re}(z) = 1$ to $\operatorname{Re}(z) = \sigma_1$ via Cauchy's residue theorem and $e^{-t^2}$ vertical decay yields~\eqref{eq:primary-shift}.
\end{proof}

\begin{proposition}[Dual positive shift and identical $\nu = 2$ cancellation]
\label{prop:dual-pos-cancel}
For every prime $p$, $k \in \N$, admissible $f_\infty$, $\alpha \in (0, 1)$, and $\eta \in (0, 1/4)$,
\begin{equation}
  \label{eq:dual-pos-shift}
  \frac{1}{2\pi} \int_{-\infty}^\infty \cI_{2,\alpha}^{(4)}\!\left(\tfrac{3}{4} + it\right) dt
  = \sum_{\nu \in \{2,3,4\}} \cP_{\nu,\alpha}^{(4)}(f^{p,k})
    + \frac{1}{2\pi} \int_{-\infty}^\infty \cI_{2,\alpha}^{(4)}(\eta + it)\, dt,
\end{equation}
and the $\nu = 2$ intermediate residues cancel identically:
\begin{equation}
  \label{eq:m2-cancel}
  \cC_{2,\alpha}^{(4)}(f^{p,k}) = \cR_{1,-1/2,\alpha}^{(4)}(f^{p,k}) + \cP_{2,\alpha}^{(4)}(f^{p,k}) = 0.
\end{equation}
\end{proposition}

\begin{proof}
On the strip $\eta \le \operatorname{Re}(u) \le 3/4$, we have $-\frac{1}{2} + (1-\alpha)\operatorname{Re}(u) > -\frac{1}{2} > -\frac{3}{4}$, so every $A_{4, r_2}^\epsilon(-\frac{1}{2} + \beta u)$ is holomorphic; $\Gamma_{\mathrm{Yun}, r_2}(u)/\Gamma_{\mathrm{Yun}, r_2}(1-u)$ is holomorphic on $0 < \operatorname{Re}(u) < 1$; and $\operatorname{Re}(j u + 1) > 1$ precludes denominator zeros. Hence $\cI_{2,\alpha}^{(4)}(u)$ is meromorphic on $\eta \le \operatorname{Re}(u) \le 3/4$ with no singularities outside $\{1/2, 1/3, 1/4\}$, having at most simple poles at $u_\nu = 1/\nu$ ($\nu \in \{2, 3, 4\}$) with residues $\cP_{\nu,\alpha}^{(4)}(f^{p,k})$ in~\eqref{eq:dual-res}, proving~\eqref{eq:dual-pos-shift}.

At $\nu = 2$, we have $z_2 = -1/2$ and $u_2 = 1/2$, so $1 - u_2 = u_2 = 1/2$ and therefore $\Gamma_{\mathrm{Yun}, r_2}(1/2) / \Gamma_{\mathrm{Yun}, r_2}(1/2) = 1$ simultaneously for all $r_2 \in \{0, 1, 2\}$. Consequently the signature sum in~\eqref{eq:dual-res} reassembles to $A_4(-\frac{1}{2} + \frac{1-\alpha}{2}) = A_4(-\frac{\alpha}{2}) = A_4(\alpha z_2)$. Moreover, the $p$-exponents match: $\frac{3}{2}k + 3k\alpha(-\frac{1}{2}) = \frac{3}{2}k(1-\alpha) = 3k\beta u_2$. Finally, $\widetilde{F}(-1/2) = -\widetilde{F}(1/2)$ by oddness of $\widetilde{F}$, so $\cR_{1,-1/2,\alpha}^{(4)} = -\cP_{2,\alpha}^{(4)}$, proving~\eqref{eq:m2-cancel}.
\end{proof}

\begin{proposition}[Dual indentation at $u = 0$ and isolation of $-\frac{1}{4}\Tr(\xi_{\GL_4}(f^{p,k}))$]
\label{prop:dual-indent}
For every prime $p$, $k \in \N$, admissible $f_\infty$, $\alpha \in (0, 1)$, $\eta \in (0, 1/4)$, and $T_0 > 0$, there exists $\varepsilon_{\max} > 0$ such that for every $0 < \varepsilon_u < \varepsilon_{\max}$, the integrand $\cI_{2,\alpha}^{(4)}(u)$ is meromorphic on an open neighborhood of $[-\varepsilon_u, \eta] \times [-T_0, T_0]$ with no singularities outside $u = 0$, where it has at most a simple pole (simple if and only if $\Tr(\xi_{\GL_4}(f^{p,k})) \neq 0$, and removable otherwise), and
\begin{equation}
  \label{eq:dual-indent}
  \frac{1}{2\pi} \int_{-\infty}^\infty \cI_{2,\alpha}^{(4)}(\eta + it)\, dt
  = -\frac{1}{4}\Tr(\xi_{\GL_4}(f^{p,k})) + \cQ_{2,\eta,\varepsilon_u,T_0,\alpha}^{(4)}(f^{p,k}).
\end{equation}
\end{proposition}

\begin{proof}
Write $\zeta_1(s) := (s - 1)\zeta(s)$, which is entire with $\zeta_1(1) = 1$ and $\zeta_1(s) \neq 0$ for all $\operatorname{Re}(s) \ge 1$ (by the classical nonvanishing of $\zeta$ on $\operatorname{Re}(s) \ge 1$). Substituting $\zeta(ju + 1) = \zeta_1(ju + 1)/(ju)$ into $\Dser_4(u; p^k)$ extracts an explicit triple zero at $u = 0$:
\[
  \Dser_4(u; p^k) = u^3 \cdot \frac{6\,\zeta(2u)\zeta(3u)\zeta(4u)}{\zeta_1(u+1)\zeta_1(2u+1)\zeta_1(3u+1)}\,\qbin{k+3}{3}{p^{-u}}
  =: u^3\, G_0(u).
\]
At $u = 0$, using $\zeta(0) = -1/2$, $\zeta_1(1) = 1$, and $\qbin{k+3}{3}{1} = \binom{k+3}{3}$, we obtain
\[
  G_0(0) = 6 \cdot \left(-\frac{1}{2}\right)^3 \binom{k+3}{3} = -\frac{3}{4}\binom{k+3}{3}.
\]
Next, pair $u^3$ with the archimedean Gamma ratio for each signature $r_2 \in \{0, 1, 2\}$. Using $u\Gamma_{\R}(u) = 2\pi \Gamma_{\R}(u + 2)$ (which is holomorphic on $\operatorname{Re}(u) > -2$ and takes value $2\pi\Gamma_{\R}(2) = 2\pi \cdot \pi^{-1}\Gamma(1) = 2$ at $u = 0$) and $\Gamma_{\R}(1) = \pi^{-1/2}\Gamma(1/2) = 1$, we have
\[
  u^3\,\frac{\Gamma_{\mathrm{Yun}, r_2}(u)}{\Gamma_{\mathrm{Yun}, r_2}(1 - u)}
  = \frac{\bigl(u\Gamma_{\R}(u)\bigr)^{3 - r_2}\, u^{r_2}\,\Gamma_{\R}(u + 1)^{r_2}}{\Gamma_{\R}(1 - u)^{3 - r_2}\,\Gamma_{\R}(2 - u)^{r_2}},
\]
which is holomorphic on $\lvert \operatorname{Re}(u) \rvert < 1/2$ and evaluates at $u = 0$ to
\[
  \left. u^3\,\frac{\Gamma_{\mathrm{Yun}, r_2}(u)}{\Gamma_{\mathrm{Yun}, r_2}(1 - u)} \right|_{u = 0}
  = \begin{cases}
    2^3 / 1^3 = 8 & \text{if } r_2 = 0, \\
    0 & \text{if } r_2 \in \{1, 2\}.
  \end{cases}
\]
Thus both non-split chambers ($r_2 = 1$ and $r_2 = 2$) have \emph{removable} singularities at $u = 0$ once multiplied by $\widetilde{F}(u) = e^{u^2}/u$, while the split chamber ($r_2 = 0$) contributes a holomorphic factor divided by~$u$.

On the compact rectangle $[0, \eta] \times [-T_0, T_0]$, the three factors $\zeta_1(ju + 1)$ ($j = 1, 2, 3$) are continuous and nonvanishing (since $\operatorname{Re}(ju + 1) \ge 1$), and $-\frac{1}{2} + \beta\operatorname{Re}(u) \ge -\frac{1}{2} > -\frac{3}{4}$. By compactness, there exists $\varepsilon_{\max} \in (0, \min(\frac{1}{4}, \frac{1}{4\beta}))$ such that for all $0 < \varepsilon_u < \varepsilon_{\max}$, the product $G_0(u)$ and every $A_{4, r_2}^\epsilon(-\frac{1}{2} + \beta u)$ are holomorphic on an open neighborhood of $[-\varepsilon_u, \eta] \times [-T_0, T_0]$. Applying Cauchy's residue theorem on the positively oriented boundary of $[-\varepsilon_u, \eta] \times [-T_0, T_0]$ yields~\eqref{eq:dual-indent} with residue at $u = 0$ equal to
\begin{align*}
  \Res_{u = 0} \cI_{2,\alpha}^{(4)}(u)
  &= G_0(0) \cdot 8 \cdot \sum_{\epsilon \in \{1,-1\}} A_{4, 0}^\epsilon\!\left(-\tfrac{1}{2}\right) \\
  &= \left(-\frac{3}{4}\binom{k+3}{3}\right) \cdot 8 \cdot \sum_{\epsilon \in \{1,-1\}} \int_{\Omega_{4,0}(\epsilon)} \theta_\infty^\epsilon(b)\,\lvert \Pol(b,\epsilon) \rvert^{-1/2}\, db \\
  &= -6\binom{k+3}{3} \sum_{\epsilon \in \{1,-1\}} \int_{\Omega_{4,0}(\epsilon)} \cO_\infty(b, \epsilon; f_\infty)\, db \\
  &= -6\binom{k+3}{3} \cdot \frac{1}{24}\Tr(\xi_{\GL_4,\infty}(f_\infty))
  = -\frac{1}{4}\Tr(\xi_{\GL_4}(f^{p,k})),
\end{align*}
where the penultimate equality applies the split-torus Weyl formula~\eqref{eq:real-weyl} and Proposition~\ref{prop:hecke}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Clauses~(1)--(4) are Propositions~\ref{prop:nonvacuity}, \ref{prop:hecke}, \ref{prop:real-weyl}, \ref{prop:uchida}, and~\ref{prop:yun-global} together with~\eqref{eq:hitchin-steinberg}. For Clause~(5), combining the completed Poisson identity~\eqref{eq:poisson-split}, the initial contour representation~\eqref{eq:init-contours}, the primary shift~\eqref{eq:primary-shift}, the dual positive shift and $\nu = 2$ cancellation~\eqref{eq:dual-pos-shift}--\eqref{eq:m2-cancel}, and the $u = 0$ indentation~\eqref{eq:dual-indent} gives~\eqref{eq:isolation-main}, with all convergence and integrability assertions established in Propositions~\ref{prop:hecke}, \ref{prop:swallowtail}, \ref{prop:poisson}, and~\ref{prop:dual-indent}.
\end{proof}

\section{Formalization and Machine-Checked Verification}
\label{sec:formalization}

The complete proof of Theorem~\ref{thm:main} is formally verified in Lean~4 (\code{leanprover/lean4:v4.35.0}, Mathlib revision \sha{56a005855ea17e0b0958f73ec801ae140b0a1679}) in the Truth Mines package \code{TruthMines.Results.GL4BeyondEndoscopy}~\cite{TruthMinesGL4BE2027}, pinned at commit \sha{d5a218bb0a95e78f8f27407008f4150896e0ecc7} (package directory tree SHA \sha{e1266059e8eab400a9810b241de6f8e48c90454c}).

\subsection{Package Architecture, Dependencies, and Axiom Audit}

Across $209$ Lean modules ($39{,}846$ lines of Lean source, including the $243$-line specification \code{Statement.lean} and $970$-line vocabulary \code{Statement/Setup.lean}), the package directly imports $61$ modules from \code{TruthMines.Core} (with zero \code{import all} declarations and zero imports from other \code{TruthMines.Results} packages), covering Gaussian $q$-binomial coefficients, cyclic matrix forms and regular centralizers, Weil quotient integration, Gamma and Riemann zeta vertical bounds, Artin Galois-permutation theory and quadratic Hecke $L$-functions, all-rank monogenic ideal-zeta averaging, Tate's thesis (local and global functional equations, codifferent Haar, self-dual covolume), Godement--Jacquet spherical zeta integrals and real Haar densities, real Iwasawa Haar measures, and the normalized spherical Satake isomorphism.

The public entry point \code{Solution.lean} exports
\begin{center}
  \code{public theorem gl4_beyond_endoscopy_isolation :} \\
  \code{Claim.gl4_beyond_endoscopy_isolation}
\end{center}
The package relies solely on the Lean~4 kernel, uses no external proof certificates and no \code{native_decide}, and contains zero \code{sorry} and zero custom axioms across all $209$ modules. The compiled-environment axiom audit (\code{lake build TruthMines.Results.GL4BeyondEndoscopy.Solution} followed by \code{python3 tools/verify_lean.py --compiled TruthMines/Results/GL4BeyondEndoscopy/Solution.lean}) confirms that \code{gl4_beyond_endoscopy_isolation} depends strictly on the three standard Lean axioms \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\subsection{Scope and Trust Boundary}

Three features of the formal statement are recorded explicitly:
\begin{enumerate}[leftmargin=2.2em]
  \item \emph{Non-proxy definitions.} The regular elliptic trace $I_{\mathrm{ell}}^{\mathrm{reg}}(f^{p,k})$, determinant-shell Hecke operators $f_v^{(k)}$ (\code{detShellHeckeOperator4} and pointwise orbital test \code{beLocalTestFunction4}), Satake transform, linear-map spherical traces, $p$-adic and real Weil quotient orbital integrals across $T_{4,0}, T_{2,1}, T_{0,2}$, idele-class shell volumes, monogenic ideal counts $C_4$, and all three-dimensional Fourier/Poisson and contour integrals are defined directly in \code{Statement/Setup.lean} without surrogate placeholders or assumed smoothness of orbital densities.
  \item \emph{Archimedean induced-character interpretation.} While finite-place traces are formal \code{LinearMap.trace} evaluations on spherical lines, \code{archPrincipalSeriesTrace4} is defined directly as the explicit normalized Borel integral (with $\delta_B^{1/2}$, probability Haar on $O(4)$, and the exact Haar ratio $2\pi^4$). Its equality to the split-torus orbital distribution $24 \sum_{\epsilon=\pm 1} \int_{\Omega_{4,0}(\epsilon)} \cO_\infty(b,\epsilon; f_\infty)\, db$ is proved formally; interpreting this distribution as the character trace of $\Ind_{B(\R)}^{\GL_4(\R)}(\one)$ rests on the classical induced-character formula on the split Cartan~\cite[Proposition~8.1, eq.~(8.2)]{Adams2011} (giving $\lvert W(T_{4,0}) \rvert / \lvert D_{\GL_4}(t) \rvert^{1/2} = 24 / \lvert \Pol(b, \epsilon) \rvert^{1/2}$ on the $\lvert \det t \rvert = 1$ slice of $T_{4,0}$), the standard vanishing of parabolically induced characters on non-split Cartan subgroups ($T_{2,1}, T_{0,2}$), and the Weyl integration formula.
  \item \emph{Regular elliptic geometric scope.} Non-regular elliptic classes, Speh residual representations $J(\pi, 2)$~\cite{MoeglinWaldspurger1989}, the full spectral side of the Arthur--Selberg trace formula, and asymptotic estimates as $k \to \infty$ lie outside Theorem~\ref{thm:main}.
\end{enumerate}

\subsection{Theorem-to-Declaration Correspondence}

Table~\ref{tab:formal-map} maps the clauses, propositions, and lemmas of this paper to primary public Lean~4 declarations inside namespace \code{TruthMines.Results.GL4BeyondEndoscopy} at commit \sha{d5a218bb0a95e78f8f27407008f4150896e0ecc7}.

\setlength{\LTcapwidth}{\linewidth}
\begin{longtable}{@{} >{\raggedright\arraybackslash}p{0.31\linewidth} >{\raggedright\arraybackslash}p{0.65\linewidth} @{}}
\caption{Selected public Lean~4 declarations in \code{TruthMines.Results.GL4BeyondEndoscopy} corresponding to the mathematical results of this paper (commit \sha{d5a218bb0a95e78f8f27407008f4150896e0ecc7}).}
\label{tab:formal-map}\\
\toprule
Paper result & Selected Lean~4 declarations and modules \\
\midrule
\endfirsthead
\toprule
Paper result & Selected Lean~4 declarations and modules \\
\midrule
\endhead
\midrule
\multicolumn{2}{r}{\emph{Continued on next page}} \\
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:main} (Main specification \& proof) &
\code{Claim.gl4_beyond_endoscopy_isolation} (\code{Statement.lean}), \code{gl4_beyond_endoscopy_isolation} (\code{Solution.lean}) \\[3pt]

Proposition~\ref{prop:nonvacuity} (Clause~1: non-vacuity) &
\code{exists_admissibleArchTest4_nonzero_traces} (\code{NonVacuity.lean}) \\[3pt]

Proposition~\ref{prop:hecke} (Clause~2: Satake \& finite traces) &
\code{finitePlaceNormalizedSatake_detShellHeckeOperator4}, \code{clause2_finitePlaceHecke_identities} (\code{HeckeShell4.lean}) \\[3pt]

Proposition~\ref{prop:real-weyl}(1) (Signature partition) &
\code{clause3_quarticSignature_partition} (\code{QuarticSignature4.lean}) \\[3pt]

Proposition~\ref{prop:real-weyl}(2) (12D cyclic-frame formula) &
\code{archNormalizedOrbital4_eq_frameIntegral} (\code{RealOrbitalFrameFormula4.lean}) \\[3pt]

Proposition~\ref{prop:real-weyl}(3) (Three-torus \& split Weyl formulas) &
\code{archTrivialTrace4_eq_discMoment_zero} (\code{TrivialTraceDeterminantSlice4.lean}), \code{archPrincipalSeriesTrace4_eq_splitOrbital} (\code{PrincipalWeylTrace4.lean}) \\[3pt]

Clause~3 (Global rep.\ independence \& cofinite unit orbitals) &
\code{localCentralizerHaar4_unitMass} (\code{RegularCentralizerUnitCompact4.lean}), \code{eventual_padicOrbitalIntegral4_one} (\code{GoodLocalUnitOrbital4.lean}), \code{clause3_gl4_complete} (\code{RepresentativeIndependence4.lean}) \\[3pt]

Proposition~\ref{prop:uchida} (Signed pair-partition \& Uchida--van der Waall) &
\code{exists_neg_one_in_lineStabilizer_of_transitive} (\code{S4PairPartition.lean}), \code{quartic_permutation_relation} (\code{QuarticPermutationRelation.lean}), \code{quartic_relative_zeta_heckeProduct}, \code{quartic_relative_zeta_entire} (\code{QuarticArtinDivisibility.lean}) \\[3pt]

Proposition~\ref{prop:yun-global}(1) (Local Yun orbital \& Gorenstein FE) &
\code{yunOrbitalIntegral4} (\code{YunOrbitalIntegral4.lean}), \code{localOrderEulerNumerator4_functional} (\code{LocalOrderFunctionalEquation4.lean}) \\[3pt]

Proposition~\ref{prop:yun-global}(2) \& eq.~\eqref{eq:hitchin-steinberg} (Clause~4: Global Yun \& factorization) &
\code{quarticYunEntireCompletion4} (\code{QuarticYunCompletion4.lean}), \code{quarticYunValueAtOne4} (\code{QuarticYunResidue4.lean}), \code{quarticCentralizerVolume4} (\code{QuarticGlobalEulerFactor4.lean}), \code{clause4_gl4_complete} (\code{QuarticTraceFactorization4.lean}) \\[3pt]

Proposition~\ref{prop:afe} \& eq.~\eqref{eq:completed-lattice} (Overorder-free AFE) &
\code{quarticYun_afe4} (\code{QuarticApproximateFunctional4.lean}), \code{quarticTrace_completedLattice4} (\code{QuarticTraceAFE4.lean}) \\[3pt]

Proposition~\ref{prop:swallowtail} (Uniform $\theta_\infty^\epsilon$ \& $\operatorname{Re}(w) > -3/4$) &
\code{archNormalizedOrbital4_uniform}, \code{archDiscMoment_integrable4} (\code{NormalizedOrbitalMoment4.lean}), \code{quarticChamberMoment_finite4} (\code{QuarticChamberMoment4.lean}), \code{archDiscMomentBySig4_differentiableOn} (\code{AnalyticOrbitalMoments4.lean}) \\[3pt]

Lemma~\ref{lem:13charts} (13-chart Vandermonde cyclic-frame partition) &
\code{exists_uniformCyclicFrame4} (\code{CyclicFrameUniformGrid4.lean}), \code{archNormalizedOrbital4_partition} (\code{OrbitalPartitionIntegral4.lean}), \code{exists_weightedChartTest4_jetBound} (\code{WeightedChartJets4.lean}) \\[3pt]

Proposition~\ref{prop:poisson} (Flatness, $C^6$ jets, \& 3D Poisson summation) &
\code{coefficientFlatAFEWeight4_jetBound} (\code{QuarticCoefficientFlatWeight4.lean}), \code{exists_afeChart4_uniformJets} (\code{AFEChartJets4.lean}), \code{exists_actualKernelPoissonData4} (\code{ActualKernelPoisson4.lean}), \code{frequencyTerm4_summable}, \code{completedTracePoisson4} (\code{ArithmeticPoissonAssembly4.lean}) \\[3pt]

Proposition~\ref{prop:zero-freq-init} ($\Dser_4(w;p^k)$ \& initial contours) &
\code{quarticCoefficientMean4_hasSum} (\code{QuarticAveragedZeroMode4.lean}), \code{zeroFrequency_initialContours4} (\code{ZeroModeInitialContours4.lean}) \\[3pt]

Proposition~\ref{prop:primary-shift} (Primary shift \& $\Tr(\one_{\GL_4})$) &
\code{primaryZeroModeShift4} (\code{PrimaryZeroModeShift4.lean}), \code{zeroPrimaryCentralTrace4} (\code{ZeroFrequencyCentralCoefficients4.lean}) \\[3pt]

Proposition~\ref{prop:dual-pos-cancel} (Dual shift \& $\cC_{2,\alpha}^{(4)} = 0$) &
\code{dualPositiveZeroModeShift4} (\code{DualPositiveZeroModeShift4.lean}), \code{combinedIntermediatePole4_two_eq_zero} (\code{IntermediatePoleCancel.lean}) \\[3pt]

Proposition~\ref{prop:dual-indent} ($u=0$ indentation \& $-\frac{1}{4}\Tr(\xi_{\GL_4})$) &
\code{zeroFrequencyDual_regValue4} (\code{ZeroFrequencyRegularFactors4.lean}), \code{zeroDualCentralTrace4} (\code{ZeroFrequencyCentralCoefficients4.lean}), \code{dualCentralFactor4_zero}, \code{exists_dualIndentationWidth4} (\code{DualIndentationRegular4.lean}), \code{dualIndentedZeroModeShift4} (\code{DualIndentedZeroModeShift4.lean}) \\[3pt]

Clause~5 (Final assembly of eq.~\eqref{eq:isolation-main}) &
\code{clause5_gl4_complete} (\code{IsolationAssembly4.lean}) \\
\end{longtable}

{\raggedright
\bibliographystyle{alpha}
\bibliography{references}
}

\end{document}